\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{xcolor}
\hypersetup{pdftitle={The same smooth initial data with and without a black hole},pdfauthor={Sebastian Drazsky}}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\RR}{\mathbb{R}}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\ang}{\operatorname{ang}}

\newcommand{\sg}{\sqrt{|g|}}
\newcommand{\sgo}{\sqrt{|g_0|}}
\newcommand{\Ac}{\mathcal{A}}
\newcommand{\Bc}{\mathcal{B}}
\newcommand{\Cc}{\mathcal{C}}
\newcommand{\Kc}{\mathcal{K}}
\newcommand{\Fc}{\mathcal{F}}
\newcommand{\Uc}{\mathcal{U}}
\newcommand{\scri}{\mathscr{I}^+}
\newcommand{\sst}{s_*}
\newcommand{\Yh}{\hat Y}
\newcommand{\ah}{\hat\alpha}
\newcommand{\ch}{\hat\chi}
\newcommand{\qg}{\mathsf{g}}
\newcommand{\That}{\hat T}
\newcommand{\step}[1]{\par\addvspace{4pt plus 1.5pt}\noindent\emph{#1}\ }
\usepackage{mathrsfs}
\newcommand{\responsibility}[1]{#1}

\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=1.6em,itemsep=2pt,topsep=3pt}
\allowdisplaybreaks[1]
\begin{document}
\abovedisplayshortskip=4pt plus 2pt
\setbox0\hbox{\normalfont\tiny$a_{a_a}$\scriptsize$a_{a_a}$\footnotesize$a_{a_a}$\small$a_{a_a}$}

\title[The same data with and without a black hole]{The same smooth initial data\\ with and without a black hole}
\author{Sebastian Drazsky}
\address{Independent researcher}
\urladdr{https://sebastiandrazsky.com}
\date{1 January 2027}
\subjclass[2020]{Primary 83C57; Secondary 83C05, 35Q76, 35A02, 83C75}
\keywords{Einstein's equations, dust, black holes, gravitational collapse, non-uniqueness, shell crossing, convex integration}

\begin{abstract}
Initial data for Einstein's equations with matter do not always decide whether a black hole forms. We construct smooth, complete, asymptotically flat data for dust, without trapped surfaces, in which an outgoing shell of matter meets an ingoing one. Up to their contact the solution is classical. Afterwards Einstein's equations and the exact conservation of energy, momentum and rest mass allow several futures: the matter comes to rest on average, as a hollow body, and no black hole ever forms; or this body rests for as long as we like and then collapses to a black hole of the whole mass; or it rests and then disperses completely. In all of them the metric around the matter is exactly the Schwarzschild metric of the same mass. All futures are globally hyperbolic, the metrics are $C^{1,1}$, and there are no surface layers. After the contact the dust is not in free fall, part of it is very fast, and the spherical symmetry is lost. We know of no earlier example of this kind with locally bounded curvature and exact conservation laws. The proof combines averaged solutions with convex integration and depends on the main theorem of a separate preprint.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The question}
Does the initial state of matter decide whether a black hole forms? As long as the solution stays smooth, it does: smooth data have a unique maximal smooth development \cite{FouresBruhat1958,ChoquetBruhatGeroch1969}; for dust that is surrounded by vacuum see \cite{ChoquetBruhatFriedrich2006}. But matter does not stay smooth. When two streams of dust meet, or when a shock forms in a gas, the classical solution ends, and it can be continued only by weaker solutions. We show that for dust, the simplest model of matter, Einstein's equations and all conservation laws then leave open even this question. The same smooth data have futures with and without a black hole.

Dust has a density $\rho\ge0$ and a velocity $u$ with $g(u,u)=-1$, and no pressure. In units with $G=c=1$ its equations are
\begin{equation}\label{eq:dust}
G^{ab}[g]=8\pi\rho\,u^au^b,\qquad\nabla_a(\rho u^a)=0 .
\end{equation}
The first equation contains the conservation of energy and momentum, $\nabla_a(\rho u^au^b)=0$, and the second one is the conservation of rest mass. For smooth solutions the second follows from the first, and the particles move on geodesics. For the solutions of this paper both equations are required, and after the contact of the streams the dust is not in free fall (Section~\ref{sec:lost}). The metrics will be of class $C^{1,1}$, that is, their first derivatives are Lipschitz continuous. Their curvature is a locally bounded function, so \eqref{eq:dust} has its usual meaning almost everywhere, and there is no room for a surface layer.

\subsection{Results}
A development of data on $\Sigma$ means here a globally hyperbolic spacetime to the future of $\Sigma$; the precise notions are in Section~\ref{sec:solutions}. We write $\Kc$ for the sphere where the two streams first touch.

\begin{mainthm}[the same data with and without a black hole]\label{thm:A}
For every $M>0$ there are spherically symmetric $C^\infty$ initial data for Einstein's equations with dust on a manifold $\Sigma\cong\RR^3$ that are complete, equal to data of the Schwarzschild metric of mass $M$ outside a ball, have a density of compact support and contain no closed trapped surface, with the following properties.
\begin{enumerate}
\item\label{A:no} \emph{No black hole.} The data have a development $\Ac$ that is future causally geodesically complete and contains no smooth achronal closed trapped surface, and from each of its points a signal reaches null infinity.
\item\label{A:yes} \emph{A black hole after an arbitrary time.} For every $T\in\{0,1,2,\dots\}$ the data have a development $\Bc_T$ that is equal to $\Ac$ outside the causal future of a compact spacelike slice of the matter, at the proper time $TM$ after all the matter has come to rest on average. Later a black hole forms in $\Bc_T$ and contains all the matter. In the vacuum around the matter, where the metric is the Schwarzschild metric of mass $M$, the black hole region is exactly $\{r\le2M\}$ and the spheres with $r<2M$ are trapped. Null infinity is complete.
\item\label{A:eq} \emph{Equations.} In $\Ac$ and in all $\Bc_T$ the metric is $C^{1,1}$, $\rho$ is bounded and $u$ is locally bounded. Equations \eqref{eq:dust} hold in the sense of distributions, and the first one holds at every point outside a locally finite family of smooth hypersurfaces. Outside the causal future of $\Kc$ all these developments are equal to the classical $C^\infty$ solution.
\end{enumerate}
\end{mainthm}

The second theorem describes the matter, and it adds a third kind of future. Where the exact metric is not spherically symmetric, inside the matter, $r$ is the area radius of its average, and the rest and the motion of the body are those of the average. For $r_0>2M$ let
\begin{equation}\label{eq:y0}
\begin{gathered}
\epsilon=\tfrac12\Big(1-\sqrt{1-2M/r_0}\,\Big),\qquad y_0=1-\epsilon-\epsilon^2,\\
v=\sqrt{1-y_0^2},\qquad\mu=\frac{y_0}{1-\epsilon}=1-\frac{\epsilon^2}{1-\epsilon}.
\end{gathered}
\end{equation}

\begin{mainthm}[rest, collapse, dispersal]\label{thm:B}
Let $M>0$ and $r_0\ge\frac{50}9M$. For every sufficiently small $\ell>0$ the data in Theorem~\textup{\ref{thm:A}} can be chosen as follows. The matter forms two disjoint shells. The inner one moves outwards and the outer one inwards, and they touch in $\Kc$, whose radius lies between $r_0$ and $r_0+\ell$, each with the speed $v$ relative to observers at constant $r$. Besides $\Ac$ the data have developments $\Bc_T$ and $\Cc_T$ for every real $T\ge0$ with the properties in Theorem~\textup{\ref{thm:A}\ref{A:eq}}. For given $T$ the three are equal outside the causal future of a slice of the matter at the time $\lfloor T\rfloor M$ after it has come to rest on average. Moreover:
\begin{enumerate}
\item\label{B:rest} \emph{$\Ac$: rest.} After a finite time all matter lies in $r_0\le r\le r_0+\ell$, for ever. Inside this body spacetime is flat, outside it is the Schwarzschild metric of mass $M$.
\item\label{B:coll} \emph{$\Bc_T$: collapse.} The body rests for the time $TM$ and then shrinks. Its outer surface passes $r=2M$ after a finite time, and we follow it until $r=\frac32M$. All events outside the causal future of the end of the rest can send signals to null infinity. No globally hyperbolic extension removes the black hole: the set of events that can send signals to null infinity stays the same.
\item\label{B:disp} \emph{$\Cc_T$: dispersal.} The body rests for the time $TM$. Then its radius grows for ever, and the growth per proper time tends to a positive limit, which is $(\mu^{-2}-1)^{1/2}$ up to an error that vanishes with $\ell$. Every ball around the centre is empty and flat after a finite time. $\Cc_T$ is future causally geodesically complete and contains no smooth achronal closed trapped surface, and from each of its points a signal reaches null infinity.
\item\label{B:out} \emph{The field outside.} In all three the metric outside the outermost layer of matter is exactly the Schwarzschild metric of mass $M$, at all times. In particular the parts $r>r_0+\ell$ of $\Ac$ and of $\Bc_T$ are isometric.
\item\label{B:iso} \emph{They are different.} No two of the spacetimes $\Ac$, $\Bc_T$, $\Cc_T$, $T\ge0$, are isometric, and no two of them are parts of one larger spacetime with the same data.
\end{enumerate}
\end{mainthm}

For $r_0=\frac{50}9M$ the speed of the streams is $v=0.456$. For large $r_0$ it is about $\sqrt{M/r_0}$, so the field can be weak and the streams can be slow. The number $\mu M$ is, in the limit of small $\ell$, the rest mass of the matter; it is a little less than $M$, which is necessary for dispersal. There are also bodies with a rest mass above $M$ and the futures $\Ac$ and $\Bc_T$ (Proposition~\ref{prop:bound}). And there are more futures: during any finite time the radius of the body can follow every sufficiently small function of time that we prescribe (Proposition~\ref{prop:free}). Figure~\ref{fig:futures} shows the three futures.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figure/futures.pdf}
\caption{The same smooth data and three futures, computed for $r_0=\frac{50}9M$ in the limit of a thin body. The averages are shown. Below: radius and time of the layers of the two streams, from data given $1M$ before the contact until all matter has arrived; time is proper time of the dust, in the same scale as the radius. Above: what can happen after the rest, which may last as long as we like; time is proper time of the body, in a scale about three times smaller. The curves for $\Bc$ and $\Cc$ belong to the two ends of the interval \eqref{eq:window} of stresses. The theorems come as close to these limits as we like, but do not reach them. In the limit the horizon starts at the centre $40.7M$ after the end of the rest, the body passes $r=2M$ after $42.6M$, and it is followed until $r=\frac32M$. Inside the interval the collapse takes longer: for $\vartheta=0.05$ in \eqref{eq:theta}, instead of $\vartheta=0$, the body passes $r=2M$ after $49.4M$. Grey: black hole region.}\label{fig:futures}
\end{figure}

\subsection{What should be known at once}\label{sec:caveats}
\begin{itemize}
\item \emph{After the contact the dust is not in free fall.} At each point it has one velocity, and energy, momentum and rest mass are conserved exactly, but the rest mass is not carried along geodesics. This is forced: no $C^{1,1}$ metric continues the classical solution beyond the contact with one velocity at each point and with dust in free fall (Proposition~\ref{prop:nofree}). If one insists on free fall, one has to admit either several velocities at one point, and this is no longer the model \eqref{eq:dust}, or a metric of lower regularity. The proposition speaks of the surroundings of $\Kc$; we do not claim that free fall fails near every later point.
\item \emph{Unresolved motion supports the body.} The body is at rest only on average. The dust in it moves on arbitrarily small scales, and the mean flux of tangential momentum acts like a pressure that balances gravity, as in Einstein's stationary cluster of circling particles \cite{Einstein1939}. We do not claim that a natural process creates it, or that the futures are equally natural.
\item \emph{Part of the matter is very fast.} If the exact solution is close to its average, then in the body at rest at $r_0=\frac{50}9M$ Lorentz factors of at least about $7.3$ relative to the mean motion must occur, and for large $r_0$ at least about $2r_0/M$ (Proposition~\ref{prop:fine}). The averages allow that this is a small part of the matter; we do not prove that it is.
\item \emph{The spherical symmetry is lost.} Data and averages are spherically symmetric, but the solutions are not, where the streams have met. This is forced, too: no spherically symmetric $C^{1,1}$ metric with one velocity and conserved rest mass continues the classical solution (Proposition~\ref{prop:nosym}).
\item \emph{The matter is not exotic.} Dust satisfies all the usual energy conditions. So does the averaged body, because its energy density $E$, its radial stress $P$ and its tangential stress $Q$ satisfy $P>0$, $Q>0$ and $P+2Q<E$, see \eqref{eq:window}.
\item \emph{The future is open inside the domain of dependence.} All futures in this paper are globally hyperbolic with the Cauchy surface $\Sigma$. So this is not the loss of prediction beyond a Cauchy horizon. We do not claim that the developments are maximal. In particular we follow $\Bc_T$ only until the surface of the body has the radius $\frac32M$; by Proposition~\ref{prop:bh}\ref{bh:ext} no globally hyperbolic extension changes which events can be seen from infinity.
\item \emph{Seen from far away nothing happens.} The mass at infinity is $M$ in all futures and there is no gravitational radiation. The difference becomes visible when light or matter arrives. Gravity outside the body never tells the body at rest from the black hole.
\item \emph{The body is a thin hollow shell, not a star}, and we give no lower bound for the thickness $\ell$ that our proof allows. In computed examples for $r_0=\frac{50}9M$ all strict inequalities for the averages hold for $\ell=0.05M$, while for $\ell=0.2M$ the dispersal violates one of them. The data are special: they are symmetric, the two streams arrive together and with equal speed, and no open set of data is claimed. The smooth past is short. For thin shells, $r_0=\frac{50}9M$ and the function $b$ in \eqref{eq:walls} that is used in Figure~\ref{fig:futures} the streams, followed backwards, become singular about $4.4M$ of proper time before the contact (computed).
\item \emph{The usual rules give a black hole here.} Two further rules are common for dust that meets: the streams pass freely through each other, or they stick together. For our data, in the limit of thin shells, both lead to a black hole; these are numerical results for $r_0=\frac{50}9M$ and $r_0=10M$ (Section~\ref{sec:rules}). What is new compared with both is the rest, the dispersal and the free waiting time.
\item \emph{No human expert has checked the proofs.} Moreover Theorems~\ref{thm:A} and~\ref{thm:B} depend on Theorem~\ref{thm:flex}, which is taken from \cite{Paper1}, a preprint that has not been refereed. In the generality stated there it has not been checked in the proof assistant Lean; what has been checked is a version for dust, with the density prescribed up to an arbitrarily small error, that is sufficient for this paper (Section~\ref{sec:ai}).
\end{itemize}
So Theorem~\ref{thm:A} is a statement about the equations of the simplest model of matter after two streams have met. It is not a statement about realistic matter, and it does not touch the vacuum equations. No step of the proofs needs a computer; the numerical inequalities in them were also checked with interval arithmetic. The values marked as computed, the times in Figure~\ref{fig:futures} and the two rules in Section~\ref{sec:rules} are ordinary numerical results, and no proof uses them.

\subsection{Idea of the proof}\label{sec:idea}
Both main theorems rest on the main theorem of \cite{Paper1}, in the form of Theorem~\ref{thm:flex} below. That paper is a preprint and has not been refereed by human experts. Section~\ref{sec:ai} says which part of it is proved formally in Lean~4. The theorem says when a smooth metric $g_0$ with a smooth conserved current $J_0$ is an average of exact solutions with dust: the energy tensor $T[g_0]$, minus the part $J_0J_0/n$ that belongs to the mean motion, must be positive definite, and $J_0$ must be longer than $n=-\tr T[g_0]$. In a frame in which $J_0=yEe_0$ and $T[g_0]=\diag(E,P,Q,Q)$ this says
\begin{equation}\label{eq:window}
P>0,\qquad Q>0,\qquad1-y<\frac{P+2Q}E<1-y^2 .
\end{equation}
Here $1/y$ is the mean energy per rest mass in the mean rest frame. A given energy content thus allows a whole interval of stresses. This interval is the freedom that we use.

We construct spherically symmetric averages. At the contact two walls start and sweep the streams, one of them slowly inwards and one slowly outwards. Between the walls the matter is on average at rest. At the end of the sweep all matter lies between the walls, and the body is static. Its tangential stress $2Q$ is the one that balances gravity, and this value lies inside the interval \eqref{eq:window}. If the stress is lowered later, the body collapses. If it is raised, the body flies apart. Energy, momentum and rest mass are conserved in all cases. In a suitable radial coordinate the body is described for every thickness by an ordinary differential equation in time and a linear one in space (Lemmas~\ref{lem:body} and~\ref{lem:bvp}), and in the limit of small thickness by explicit formulas. Then the theorem of \cite{Paper1} turns averages into exact solutions, without changing anything outside the region where the streams have met.

\subsection{Relation to earlier work}\label{sec:earlier}
\emph{Dust.} Gravitational collapse was first computed for dust \cite{OppenheimerSnyder1939}, and the spherically symmetric solutions are known explicitly \cite{Tolman1934,Bondi1947}. In general they become singular when layers of dust cross \cite{YodzisSeifertMuller1973}. The first continuation beyond such a crossing, in a special case, is due to Papapetrou and Hamoui \cite{PapapetrouHamoui1967}. There the layers pass freely through each other. In the general case the region where they overlap is bounded by caustics; this was studied by Clarke and O'Donnell \cite{ClarkeODonnell1992}, and Bick \cite{Bick2025} constructs solutions with two dusts next to a caustic, with metrics of class $C^{1,1/2}$. The free passage of thin shells through each other was studied in \cite{NunezOliveiraSalim1993,NakaoIdaSugiura1999,IdaNakao1999,BarkovBelinskiBisnovatyiKogan2002,CardosoRocha2016}, where one shell can be expelled and the other can form a black hole.

That Einstein's equations and the word ``dust'' do not fix the continuation was stated by Frauendiener and Klein \cite{FrauendienerKlein1995} for infinitely thin shells: the momentum transfer at the crossing is free. Nolan \cite{Nolan2003} constructed global weak solutions beyond a crossing of shells, which are not unique, with metrics that are bounded but not continuous. As Smith remarks \cite[Section~1.4]{Smith2026}, the matter on the singular surfaces in them obeys no prescribed law and is not dust. Other rules for the continuation are discussed in \cite{HusainMehmood2025,FazziniMehmood2025}. Smith \cite{Smith2026} proves that the rule ``dust that meets forms a thin shell'' gives existence and uniqueness, in a class of piecewise smooth solutions, for generic data of spherical dust that falls inwards everywhere; these solutions contain surface layers. It does not apply directly to our data, where the inner stream moves outwards.

As long as solutions are smooth, the data decide. For the Einstein--Euler system they can be chosen without trapped surfaces and such that one forms \cite{AnYu2026}. For collisionless matter in spherical symmetry the final mass of the black hole, as a fraction of the total mass, can be prescribed by the choice of the data \cite{DAmbrosio2026}, and two clouds with the same enclosed mass at every radius can have opposite fates \cite{Hong2026}. There the full data differ, and they determine the future. Here the data are the same.

New here is, to our knowledge, that one set of $C^\infty$ data has futures without a black hole, with a black hole after an arbitrary time, and with complete dispersal, with $C^{1,1}$ metrics, without surface layers and with all conservation laws. We know of no earlier example of data for which Einstein's equations with matter leave open whether a black hole forms, in a class of solutions with locally bounded curvature and exact conservation laws (searches up to 1 January 2027).

\emph{Convex integration.} The method goes back to Nash \cite{Nash1954} and Kuiper \cite{Kuiper1955a} and was carried over to fluids by De Lellis and Sz\'ekelyhidi \cite{DeLellisSzekelyhidi2009,DeLellisSzekelyhidi2010}. For the compressible Euler equations it shows that bounded entropy solutions are not unique, also for Lipschitz continuous data \cite{ChiodaroliDeLellisKreml2015} and for smooth data \cite{ChiodaroliEtAl2021}. For Einstein's equations with a fluid it was developed in \cite{Paper1}, and \cite{Paper2} applies it to shock waves: there the futures of one set of smooth data differ behind a shock, for a short time. The present paper is about differences on the largest scale: the fate of all the matter. It uses \cite{Paper1} only through Theorem~\ref{thm:flex} below. That averages of small-scale motion act as a stress in Einstein's equations is well known \cite{Burnett1989,GreenWald2011}; for matter without collisions compare \cite{Andreasson2011}.

\emph{Order of the paper.} Section~\ref{sec:setting} collects definitions and tools. Sections~\ref{sec:body} to~\ref{sec:futures} construct the averages, Section~\ref{sec:exact} the exact spacetimes. Section~\ref{sec:global} proves completeness and the statements on black holes, and with them Theorems~\ref{thm:A} and~\ref{thm:B}, except for the last item of Theorem~\ref{thm:B}, which is proved in Section~\ref{sec:lost}, where we also describe what the contact changes. Section~\ref{sec:discussion} discusses other rules and other matter, and Section~\ref{sec:ai} says what was proved formally and what was computed.

\section{Setting and tools}\label{sec:setting}

\subsection{Conventions and solutions}\label{sec:solutions}
The signature is $(-,+,+,+)$, $G=c=1$, and from now on $M=1$. This is no restriction, since $(g,\rho,u)\mapsto(L^2g,L^{-2}\rho,L^{-1}u)$ maps solutions with dust to solutions with dust. For a metric $g$ we write $T^{ab}[g]=G^{ab}[g]/8\pi$ and $\tr T=g_{ab}T^{ab}$. For a timelike vector $J$ let $|J|=(-g(J,J))^{1/2}$. A symmetric tensor $A^{ab}$ is positive definite if $A^{ab}\xi_a\xi_b>0$ for all covectors $\xi\ne0$. Smooth means $C^\infty$. A function or tensor is $C^{1,1}$ if it is $C^1$ and its first derivatives are locally Lipschitz continuous.

\begin{definition}\label{def:sol}
A \emph{solution} is a time-oriented manifold, possibly with a spacelike boundary, with a $C^{1,1}$ metric $g$, a bounded measurable function $\rho\ge0$ and a measurable, locally bounded, future unit timelike vector field $u$, such that $G^{ab}[g]=8\pi\rho u^au^b$ almost everywhere and $\nabla_a(\rho u^a)=0$ in the sense of distributions.
\end{definition}

The second derivatives of a $C^{1,1}$ metric are locally bounded functions, and they are also its distributional derivatives. So the first equation holds in the sense of distributions, and no part of the curvature sits on a hypersurface. It follows that $\nabla_a(\rho u^au^b)=0$ as a distribution: mollified metrics $g_i$ converge to $g$ in $C^1$, their second derivatives are bounded and converge almost everywhere, so $G[g_i]\to G[g]$ in $L^1_{loc}$, and $\nabla_aG^{ab}=0$ passes to the limit.

Causality theory for $C^{1,1}$ metrics is the same as for smooth ones in all respects that we need \cite{ChruscielGrant2012,KunzingerEtAl2014}. The geodesic equation has Lipschitz continuous coefficients, so its solutions exist and are unique.

\begin{definition}\label{def:dev}
Let data on $\Sigma$ be given. A \emph{development} is a solution $(\mathcal M,g,\rho,u)$ on a manifold with boundary $\partial\mathcal M=\Sigma$ to the past, that is smooth near $\Sigma$ and induces the data there, such that every past inextendible causal curve ends on $\Sigma$ and the causal past of every point is compact.
\end{definition}

If a thin collar before $\Sigma$ is added, on which the smooth solution exists as well, $\Sigma$ is a Cauchy surface in the usual sense. The spacetimes below equal a Schwarzschild metric near infinity, so null infinity $\scri$ is the usual one. A point \emph{can send a signal to infinity} if a future causal curve from it reaches the Schwarzschild region and ends there as an outgoing radial light ray with $r\to\infty$; this means that it lies in $J^-(\scri)$. The complement of $J^-(\scri)$ is the black hole region. Null infinity is complete if the Schwarzschild region contains $r>R$ for some $R$ and all later static times.

\subsection{From averages to exact solutions}
The following is the main theorem of \cite{Paper1} for dust, together with its supplement on the behaviour at the boundary. If $J$ is a timelike vector field, $|\cdot|_J$ denotes the norm of tensors that is the Euclidean norm of the components in an orthonormal frame with first vector $J/|J|$, and $\ang(J,J')$ is the hyperbolic angle between two future timelike vectors.

\begin{definition}\label{def:strict}
A \emph{strict subsolution} for dust on an open set $\Omega\subset\RR^4$ is a smooth Lorentzian metric $g_0$ with a smooth timelike vector field $J_0$ such that $\nabla_aJ_0^a=0$, and with $n:=-\tr T[g_0]$
\[
n>0,\qquad |J_0|>n,\qquad A_0:=T[g_0]-\tfrac1n\,J_0J_0\ \text{ positive definite.}
\]
\end{definition}

\begin{theorem}[{\cite[Theorem B and Lemma 5.4]{Paper1}}]\label{thm:flex}
Let $(g_0,J_0)$ be a strict subsolution for dust on $\Omega$ and $\eta_0:\Omega\to(0,1)$ continuous. There are a Lorentzian metric $g\in C^2(\Omega)$ and a continuous unit timelike vector field $u$ with
\begin{enumerate}
\item $G^{ab}[g]=8\pi n\,u^au^b$ at every point of $\Omega$;
\item $\nabla_a(nu^a)=0$ in the sense of distributions;
\item $|g-g_0|+|\partial g-\partial g_0|\le\eta_0$, and $\sg\,nu^a=\sgo\,J_0^a+\partial_b\beta^{ab}$ with a continuous antisymmetric $\beta$, $|\beta|\le\eta_0$; moreover $J_0$ is timelike for $g$ and $g(u,J_0)<0$.
\end{enumerate}
Suppose in addition that every point of $\partial\Omega$ has a neighbourhood in which, with some constant $K_0$,
\begin{equation}\label{eq:bdcond}
\tr A_0\ge\frac{|A_0|}{K_0},\qquad|A_0|\le K_0n,\qquad|J_0|\le K_0n
\end{equation}
in the norm $|\cdot|_{J_0}$. Then $g$ and $u$ can be chosen such that every point of $\partial\Omega$ has a neighbourhood in which $|\partial^2(g-g_0)|_{J_0}\le Kn$, $\ang(J_0,u)\le K$ and $|u|_{J_0}\le K$ with some constant $K$.
\end{theorem}

The density of the exact solution is thus the given smooth function $n$; only the velocity is not smooth. One and the same metric satisfies the bounds near all points of $\partial\Omega$; the constant $K$ depends only on $K_0$, and $K_0$ may depend on the point.

We shall extend solutions from $\Omega$ by the background $g_0$. Two elementary facts make this possible for every open set, whatever its boundary looks like. Let $d(x)=\dist(x,\RR^4\setminus\Omega)$.

\begin{lemma}[extension by zero]\label{lem:ext}
Let $\phi\in C^2(\Omega)$ with $|\phi|+|\partial\phi|\le Kd^2$ and $|\partial^2\phi|\le K$ near a point $p\in\partial\Omega$. Then $\phi$, extended by $0$, is $C^{1,1}$ near $p$.
\end{lemma}
\begin{proof}
The extended function has the derivative $0$ at the points of $\partial\Omega$. Let $x,x'$ be near $p$. If the segment between them lies in $\Omega$, then $|\partial\phi(x)-\partial\phi(x')|\le K|x-x'|$. If not, it contains a point outside $\Omega$, so $d(x),d(x')\le|x-x'|$ and the difference is at most $2K|x-x'|^2$.
\end{proof}

\begin{lemma}[no layer]\label{lem:nolayer}
Let $\beta^{ab}$ be continuous and antisymmetric on $\Omega$, $|\beta|\le Kd^2$, and let the distribution $f^a=\partial_b\beta^{ab}$ on $\Omega$ be a locally bounded function up to the boundary. Then $\partial_b(1_\Omega\beta^{ab})=1_\Omega f^a$ on $\RR^4$ as distributions; in particular $\partial_a(1_\Omega f^a)=0$.
\end{lemma}
\begin{proof}
Let $\chi_s$ be smooth, $0\le\chi_s\le1$, $\chi_s=0$ where $d\le s$, $\chi_s=1$ where $d\ge2s$, $|\partial\chi_s|\le K'/s$. For a test function $\varphi$
\[
\int_\Omega f^a\varphi\,dx=\lim_{s\to0}\int\chi_s\varphi\,\partial_b\beta^{ab}dx=-\lim_{s\to0}\int\big(\varphi\,\partial_b\chi_s+\chi_s\,\partial_b\varphi\big)\beta^{ab}dx=-\int_\Omega\beta^{ab}\partial_b\varphi\,dx,
\]
because $|\beta^{ab}\partial_b\chi_s|\le K'Ks^{-1}(2s)^2$. The last claim holds because $\beta$ is antisymmetric.
\end{proof}

\subsection{Spherical symmetry}
Let $g=\qg+r^2d\Omega^2$ with a Lorentzian metric $\qg$ on a surface, and $d\Omega^2$ the metric of the unit sphere. The mass function $m$ is defined by $|\nabla r|^2=1-2m/r$. Let $T=T[g]$; its angular part is $Q$ times the metric of the sphere. Einstein's equations are equivalent to
\begin{equation}\label{eq:hess}
\nabla_a\nabla_br=\frac m{r^2}\,\qg_{ab}-4\pi r\big(T_{ab}-\qg_{ab}\tr_{\qg}T\big)
\end{equation}
on the surface, together with the conservation law $D_a(r^2T^a{}_b)=2rQ\,\partial_br$, $D$ the derivative of $\qg$. Let $\sigma$ be the proper time on a timelike curve in the surface, $\mathfrak t$ its unit tangent, $\nu$ a unit normal and $k=\qg(\nu,\nabla_{\mathfrak t}\mathfrak t)$ its acceleration. Then \eqref{eq:hess} gives
\begin{equation}\label{eq:curve}
\frac{d^2r}{d\sigma^2}=-\frac m{r^2}-4\pi r\,T(\nu,\nu)+k\,\nu(r),\qquad\nu(r)^2=1-\frac{2m}r+\Big(\frac{dr}{d\sigma}\Big)^2 .
\end{equation}

\begin{lemma}[matching]\label{lem:match}
Let two smooth spherically symmetric spacetimes be bounded by timelike hypersurfaces $S$, $S'$ that consist of spheres. Let the normals $\nu$, $\nu'$ point out of the first and into the second one, and let $r$, $m$ and $T(\nu,\nu)$ agree on $S$ and $S'$ as functions of proper time $\sigma$, with $\nu(r)>0$ and $\nu'(r)>0$. If $S$ and $S'$ are identified, the metric is $C^{1,1}$ in Gaussian coordinates $(\sigma,\zeta)$, where $\zeta$ is the signed distance from $S$.
\end{lemma}
\begin{proof}
The first fundamental forms $-d\sigma^2+r^2d\Omega^2$ agree. By \eqref{eq:curve} the functions $\nu(r)$ and $k$ agree, and these two functions determine the second fundamental form. So the components of the metric in Gaussian coordinates and their first derivatives agree on $\zeta=0$, and the metric is smooth on each side.
\end{proof}

\section{Averaged matter}\label{sec:body}

\subsection{The interval of stresses}
\begin{lemma}\label{lem:window}
Let $T[g_0]=\diag(E,P,Q,Q)$ in an orthonormal frame $e_0,\dots,e_3$, $E>0$, and $J_0=yEe_0$ with $0<y<1$. Put $X=(P+2Q)/E$. The algebraic conditions in Definition~\textup{\ref{def:strict}} hold if and only if
\begin{equation}\label{eq:strict}
P>0,\qquad Q>0,\qquad1-y<X<1-y^2 .
\end{equation}
\end{lemma}
\begin{proof}
$n=E-P-2Q=(1-X)E$. So $|J_0|>n$ is $X>1-y$. The tensor $A_0$ is $\diag(E-y^2E/(1-X),P,Q,Q)$, and its first entry is positive if and only if $1-X>y^2$. Then also $n>0$.
\end{proof}

\subsection{A body for every thickness}
Fix $\ell\ge0$, $r_0$ and $y_0$. The radial coordinate in the following lemma is the mass $m$ itself, which runs from $0$ at the inner surface to $1$ at the outer one. The functions $R(\tau)$, $U(\tau)$, $y(\tau)$ are the inner radius, the velocity and the rest mass per energy.

\begin{lemma}[the averaged body]\label{lem:body}
Let $R>0$, $U$, $0<y<1$ and $\chi>0$ be smooth functions of $\tau$ with
\begin{equation}\label{eq:Ry}
R'=U,\qquad y'=\frac{U\chi y}R,
\end{equation}
and let $\alpha=U'$, $h=\ell y/y_0$ with $\ell>0$, $r=R+hm$, $W^2=1+U^2-2m/r>0$. Let $Y(\tau,m)$ be a smooth solution of the linear equation
\begin{equation}\label{eq:Y}
\partial_mY=\frac\chi R-\varphi,\qquad\varphi=\frac1{W^2}\Big(\alpha+\frac Yr+\frac m{r^2}\,e^\Phi\Big),\qquad e^\Phi:=1+h\Big(\frac{\chi m}R-Y\Big)>0 .
\end{equation}
Consider the metric
\begin{equation}\label{eq:g0}
g_0=-e^{2\Phi}d\tau^2+\frac{h^2}{W^2}\,(dm+UY\,d\tau)^2+r^2d\Omega^2,\qquad e_0=e^{-\Phi}(\partial_\tau-UY\,\partial_m),\quad e_1=\frac Wh\,\partial_m .
\end{equation}
\begin{enumerate}
\item\label{body:kin} $e_0(r)=U$, $e_1(r)=W$, and $m$ is the mass function. The acceleration of $e_0$ is $We^{-\Phi}\varphi\,e_1$, its expansion in the direction $e_1$ is $0$ and in the directions of the spheres $U/r$.
\item\label{body:T} $T[g_0]=\diag(E,P,Q,Q)$ in the frame $e_0,e_1$, completed by unit vectors tangent to the spheres, with
\begin{equation}\label{eq:EPQ}
E=\frac1{4\pi hr^2},\qquad\frac PE=hYe^{-\Phi},\qquad\frac{2Q}E=\chi\,\frac rR\,e^{-\Phi}.
\end{equation}
\item\label{body:J} The current $J_0=yEe_0$ is conserved.
\item\label{body:X} $\displaystyle X-\chi=h\,e^{-\Phi}\Big(\chi(1-\chi)\frac mR+(1+\chi)Y\Big)$ for $X=(P+2Q)/E$.
\end{enumerate}
\end{lemma}

The first equation of \eqref{eq:Ry} defines $U$, the second one is the balance of energy: the work of the tangential stress $\chi$ changes the energy per rest mass. If the body is at rest, $U=0$, then $\chi$ may still depend on time; then $R$, $y$ and $h$ are constant.

\begin{proof}
From \eqref{eq:Ry} we get $h'/h=U\chi/R$, so $\partial_\tau r=U(1+h\chi m/R)$ and $e_0(r)=e^{-\Phi}(\partial_\tau r-hUY)=U$. Clearly $e_1(r)=W$. So $|\nabla r|^2=W^2-U^2=1-2m/r$.

\emph{Rates of change.} We have $WW_\tau=U\alpha+\frac m{r^2}\,\partial_\tau r$ and $WW_m=-\frac1r+\frac{hm}{r^2}$. Therefore
\begin{align}
\frac Wh\Big(\partial_\tau\frac hW-\partial_m\frac{hUY}W\Big)
&=U\Big[\frac\chi R-\partial_mY-\frac1{W^2}\Big(\alpha+\frac m{r^2}\Big(1+\frac{h\chi m}R-hY\Big)+\frac Yr\Big)\Big]=0,\label{eq:K11}\\
e_0(W)&=\frac{e^{-\Phi}}W\Big(U\alpha+\frac m{r^2}\,\partial_\tau r+\frac{UY}r-\frac{hmUY}{r^2}\Big)=e^{-\Phi}UW\varphi .\label{eq:e0W}
\end{align}
The left side of \eqref{eq:K11}, multiplied by $e^{-\Phi}$, is the expansion of $e_0$ in the direction $e_1$. Since $\partial_me^\Phi=h(\chi/R-\partial_mY)=h\varphi$, the acceleration is $e_1(\Phi)\,e_1=We^{-\Phi}\varphi\,e_1$. This proves \ref{body:kin}.

\emph{The energy tensor.} We evaluate \eqref{eq:hess} in the frame. The mixed component of $\nabla\nabla r$ is $e_0(W)-We^{-\Phi}\varphi\,U=0$ by \eqref{eq:e0W}, so $T(e_0,e_1)=0$. The component $(e_1,e_1)$ is $e_1(W)=\frac m{r^2}-\frac1{hr}$, and \eqref{eq:hess} says that it equals $\frac m{r^2}-4\pi rE$. The component $(e_0,e_0)$ is $e^{-\Phi}\alpha-W^2e^{-\Phi}\varphi=-\frac m{r^2}-\frac{Ye^{-\Phi}}r$, and it equals $-\frac m{r^2}-4\pi rP$. This gives $E$ and $P$. The conservation law in the direction $e_1$ reads
\[
2rQW=e_1(r^2P)+r^2(E+P)We^{-\Phi}\varphi=\frac{We^{-\Phi}}{4\pi h}\,(\partial_mY+\varphi)=\frac{We^{-\Phi}}{4\pi h}\,\frac\chi R,
\]
where we used $4\pi r^2P=Ye^{-\Phi}$ and $\partial_m\Phi=h\varphi e^{-\Phi}$. This gives $Q$.

\emph{The current.} The volume density of $g_0$ is $e^\Phi\frac hWr^2$ times that of the sphere. So $\nabla_aJ_0^a=0$ is $\partial_\tau(y/W)=\partial_m(UYy/W)$, and this is \eqref{eq:K11}, as $h/y$ is constant. Statement \ref{body:X} follows from $X=e^{-\Phi}\big(hY+\chi(1+\frac{hm}R)\big)$ and the definition of $e^\Phi$.
\end{proof}

By \ref{body:kin} the proper thickness $\int h\,dm/W$ of the body is carried along without stretching. Statement \ref{body:X} shows why this coordinate is useful: if $Y\ge0$, then $X\ge\chi$, so the lower inequality in \eqref{eq:strict} holds for every thickness if $\chi>1-y$.

\subsection{The equation in the radial direction}
The surfaces of the body are $m=0$ and $m=1$. To attach vacuum there we need $P=0$, that is
\begin{equation}\label{eq:BC}
Y(\tau,0)=Y(\tau,1)=0 .
\end{equation}
Equation \eqref{eq:Y} is of first order, so the second condition determines $\alpha$, that is, the motion. Large radii will matter, so we scale out powers of $z:=1/R$. Put
\[
Y=z^2\Yh,\qquad\alpha=z^2\ah,\qquad\chi=z\ch,\qquad w=U^2 .
\]
Then \eqref{eq:Y} becomes
\begin{equation}\label{eq:Yh}
\begin{gathered}
\partial_m\Yh=\ch-\frac1{W^2}\Big(\ah+\frac{z\Yh}{1+hzm}+\frac{m\,e^\Phi}{(1+hzm)^2}\Big),\\
e^\Phi=1+hz^2(\ch m-\Yh),\qquad W^2=1+w-\frac{2mz}{1+hzm}.
\end{gathered}
\end{equation}

\begin{lemma}\label{lem:bvp}
Let $\mathcal P$ be a compact set of parameters $(z,w,\ch)\in[0,\infty)^3$ with $1+w>2z$. There is $h_0>0$ such that for $(z,w,\ch)\in\mathcal P$ and $h\in[0,h_0]$ there is exactly one number $\ah=\ah(z,w,\ch,h)$ for which \eqref{eq:Yh} has a solution $\Yh$ on $[0,1]$ with $\Yh(0)=\Yh(1)=0$. Both $\ah$ and $\Yh$ are smooth functions of $(z,w,\ch,h)$ and $m$, and $c\,m(1-m)\le\Yh\le C$ on $[0,1]$ with constants $c,C>0$. For $h=0$, with $W_-=\sqrt{1+w}$ and $W_+=\sqrt{1+w-2z}$,
\begin{equation}\label{eq:thin}
\begin{gathered}
Y=(\chi+\tfrac12)(W_--W)(W-W_+)=\frac{4z^2(\chi+\frac12)\,m(1-m)}{(W_-+W)(W+W_+)},\\
\alpha=z\Big[(\chi+\tfrac12)W_-W_+-\tfrac12W_-^2\Big].
\end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
The equation is linear in $(\Yh,\ah)$. If $\Yh(0)=0$, the derivative $\delta=\partial\Yh/\partial\ah$ satisfies $\partial_m\delta=-W^{-2}-q\delta$, $\delta(0)=0$, with a bounded function $q$. So $\delta(1)<0$, and $\Yh(1)=0$ has exactly one solution $\ah$, which depends smoothly on the parameters. For $h=0$ use $W$ as variable: $W\,dW=-z\,dm$ and \eqref{eq:Y} give $W\frac{dY}{dW}-Y=-(\chi+\frac12)W^2+R\alpha+\frac12W_-^2$. The solutions are $Y=CW-(\chi+\frac12)W^2-R\alpha-\frac12W_-^2$. The zeros must be $W_-$ and $W_+$, which gives \eqref{eq:thin}. Finally $\Yh/(m(1-m))$ is a continuous function of $m\in[0,1]$ and of the parameters, because $\Yh$ is smooth and vanishes at $m=0,1$. It is positive for $h=0$ by \eqref{eq:thin}, so it is bounded below by a positive constant for small $h$.
\end{proof}

\subsection{Rest mass}
The rest mass of the body is $\int4\pi r^2\,yE\,\frac hW\,dm=y\int_0^1\frac{dm}W$. By \eqref{eq:K11} and \eqref{eq:BC} it does not change in time. Let $F(x)=1-\frac{2x}{r_0+\ell x}$, and let
\begin{equation}\label{eq:mul}
\mu_\ell=y_0\int_0^1F^{-1/2}dx
\end{equation}
be its value for the body at rest with $R=r_0$, $y=y_0$, $h=\ell$. For bodies that develop from it
\begin{equation}\label{eq:restmass}
\int_0^1\Big(1+w-\frac{2mz}{1+hzm}\Big)^{-1/2}dm=\frac{\mu_\ell}y,\qquad h=\frac{\ell y}{y_0}.
\end{equation}
The left side decreases strictly in $w$. So \eqref{eq:restmass} determines $U^2=w$ as a smooth function of $z$ and $y$,
\begin{equation}\label{eq:Uell}
U^2=\Uc_\ell(z,y),\qquad\Uc_\ell(0,y)=\frac{y^2}{\mu_\ell^2}-1 .
\end{equation}
For $\ell=0$ the integral is $R(W_--W_+)$. With $N=\mu_0/y$ this gives $W_--W_+=zN$, and as $W_-^2-W_+^2=2z$,
\begin{equation}\label{eq:Wpm}
W_\mp=\frac1N\pm\frac{zN}2,\qquad\Uc_0=W_-^2-1 .
\end{equation}
This is the equation of motion of a thin shell of proper mass $N$. It is valid as long as $W_+>0$, that is $zN^2<2$. On compact sets of $(z,y)$ with this property $\Uc_\ell$ is defined for small $\ell$ and depends smoothly on $(z,y,\ell)$, $\ell\ge0$.

\section{The two streams meet}\label{sec:sweep}

\subsection{Parameters}
Let $r_0\ge\frac{50}9$ and let $\epsilon,y_0,v$ be as in \eqref{eq:y0}, $\gamma=1/y_0$. Then $0<\epsilon\le\frac1{10}$. We also use $\kappa=1/r_0$ and $\sst=1-\epsilon$. The following identities are immediate:
\begin{equation}\label{eq:par}
\kappa=2\epsilon(1-\epsilon),\quad\sqrt{1-2\kappa}=1-2\epsilon,\quad v^2=\epsilon(1-\epsilon^2)(2+\epsilon),\quad\frac{v^2}\kappa=\frac{(1+\epsilon)(2+\epsilon)}2\ge1 .
\end{equation}

\subsection{The region between the walls}
Between the walls the averaged matter is the body of Lemma~\ref{lem:body} at rest: $R=r_0$, $U=0$, $y=y_0$, $h=\ell$, with a stress $\chi=\chi(t)$ that depends on the time $\tau=t$. The part of it that the walls have reached at the time $t$ is $x_-(t)\le m\le x_+(t)$. With $F$ as before \eqref{eq:mul} let
\[
q(x)=v\int_0^xF(x')^{-1/2}dx',\qquad\lambda_1=\tfrac12q(1),\qquad q(x_*)=\lambda_1 .
\]
We choose $b\in C^\infty(\RR)$ with $b=0$ for $t\le0$, $b=1$ for $t\ge t_1$ and $b'>0$ between, and define
\begin{equation}\label{eq:walls}
\lambda(t)=\lambda_1b(t),\qquad q(x_\pm(t))=\lambda_1\pm\lambda(t),\qquad\text{so that}\quad x_\pm'=\pm\frac{\lambda'}v\sqrt{F(x_\pm)} .
\end{equation}
So $x_\pm=x_*$ for $t\le0$, and the walls reach the surfaces $m=0,1$ at $t=t_1$. Since $\lambda/v$ is a rest mass divided by $y_0$, each wall sweeps the same rest mass in the same time. For $\ell=0$ we have $\lambda_1=v/2\sst$. We take $t_1=2.1\,v\,r_0$; then the mean of $r_0\lambda'$ over $[0,t_1]$ is $1/(4.2\,\sst)\le0.265$ for $\ell=0$, and $b$ can be chosen such that
\begin{equation}\label{eq:a}
0\le a(t):=r_0\lambda'(t)\le0.3\qquad\text{for all small }\ell .
\end{equation}

\begin{lemma}\label{lem:sweep}
For small $\ell>0$ there are smooth functions $\chi(t)$ and $Y(t,m)$, $t\in\RR$, $m$ in a neighbourhood of $[0,1]$, that satisfy \eqref{eq:Y} with $R=r_0$, $U=\alpha=0$, $y=y_0$, $h=\ell$, and
\begin{equation}\label{eq:wallBC}
Y(t,x_\pm(t))=\lambda'(t),\qquad\text{and}\quad\partial_mY(t,x_*)=0\ \text{ for }t\le0 .
\end{equation}
For $t>0$ and $x_-<m<x_+$ we have $Y>\lambda'\ge0$. For $t\le0$ and for $t\ge t_1$ they do not depend on $t$. For $\ell\to0$ they converge uniformly, with all derivatives, to the functions
\begin{equation}\label{eq:sweepthin}
\begin{gathered}
Y-\kappa a=(\chi+\tfrac12)(s_--s)(s-s_+),\qquad\chi+\tfrac12=\frac{\frac12+\kappa a}{\sst^2-\epsilon^2b^2},\\
\text{where}\quad s=\sqrt{1-2\kappa m},\qquad s_\mp=\sst\pm\epsilon b .
\end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
At a fixed time the unknowns are the number $\chi$ and a solution $Y$ of a linear equation of first order, that is two numbers, and we replace the two conditions at $x_\pm$ by $Y(x_-)=\lambda'$ and $\int_0^1\partial_mY(x_-+\theta(x_+-x_-))\,d\theta=0$. For $x_-=x_+$ this includes the second condition in \eqref{eq:wallBC}. This is a linear system for two unknowns whose coefficients are smooth functions of $(\lambda,\lambda',\ell)$, also at $\lambda=0$ and $\ell=0$. For $\ell=0$ equation \eqref{eq:Y} is $s\frac{dY}{ds}-Y=-(\chi+\frac12)s^2+\frac12$ in the variable $s$, with the solutions $Y=Cs-(\chi+\frac12)s^2-\frac12$. The homogeneous solutions $s(C-\chi_hs)$ do not vanish at two points, or doubly at one point, unless $C=\chi_h=0$. So the system is regular for $\ell=0$, and therefore for small $\ell$. The conditions $Y(s_\pm)=\kappa a$ give \eqref{eq:sweepthin}, because $s_-+s_+=2\sst$, $s_-s_+=\sst^2-\epsilon^2b^2$, and because \eqref{eq:walls} is $s_\mp=\sst\pm\kappa\lambda/v$ with $\kappa\lambda_1/v=\epsilon$. The function $(Y-\lambda')/\big((m-x_-)(x_+-m)\big)$ is continuous in all variables, also where $x_-=x_+$, since it is a second divided difference of $Y$ with the opposite sign. For $\ell=0$ it is positive by \eqref{eq:sweepthin}. By compactness it is positive for small $\ell$.
\end{proof}

For $t\ge t_1$ this is a static body. We write $\chi_A(\ell)$ for its value of $\chi$, and by \eqref{eq:sweepthin}
\begin{equation}\label{eq:XA}
\chi_A(0)=\frac1{2(1-2\epsilon)}-\frac12=\frac\epsilon{1-2\epsilon}=:X_A .
\end{equation}

\begin{lemma}\label{lem:sweepstrict}
For small $\ell$ the inequalities \eqref{eq:strict} hold for all $t>0$, $x_-<m<x_+$, and $X-(1-y_0)$ and $1-y_0^2-X$ are bounded below by a positive constant there and at the walls. In particular
\begin{equation}\label{eq:XAwindow}
1-y_0<X_A<1-y_0^2 .
\end{equation}
\end{lemma}
\begin{proof}
$P>0$ and $Q>0$ follow from \eqref{eq:EPQ} and Lemma~\ref{lem:sweep}. By Lemma~\ref{lem:body}\ref{body:X} the function $X$ converges uniformly to the $\chi$ of \eqref{eq:sweepthin}, so it is enough to prove the two bounds for the latter. As $a,b\ge0$,
\[
\chi-(1-y_0)\ge\frac12\Big(\frac1{\sst^2}-1\Big)-\epsilon-\epsilon^2=\frac{\epsilon^2}{\sst^2}\Big(\frac12+\epsilon-\epsilon^2\Big)>0 .
\]
As $a\le0.3$ and $b\le1$, and $\sst^2-\epsilon^2=1-2\epsilon$,
\[
\chi\le\frac{\frac12+0.6\,\epsilon(1-\epsilon)}{1-2\epsilon}-\frac12=\epsilon\,\frac{1.6-0.6\,\epsilon}{1-2\epsilon}.
\]
By \eqref{eq:par} we have $1-y_0^2=\epsilon(2+\epsilon-2\epsilon^2-\epsilon^3)$, and
\[
(1-2\epsilon)(2+\epsilon-2\epsilon^2-\epsilon^3)-(1.6-0.6\,\epsilon)=0.4-2.4\,\epsilon-4\epsilon^2+3\epsilon^3+2\epsilon^4\ge0.12 .
\]
The case $a=0$, $b=1$ is \eqref{eq:XAwindow}.
\end{proof}

\subsection{The streams}
We now attach the streams to the walls. The outer stream consists of layers that are labelled by the time $t$ at which they arrive. The layer $t$ contains the mass $x_+(t)$ in its interior and moves freely until it arrives. Relative to the matter at rest, the wall moves with the velocity
\begin{equation}\label{eq:V}
V=\frac\ell W\,x_+'\,e^{-\Phi}=\frac{\ell\lambda'e^{-\Phi}}v\ge0,\qquad\text{and}\quad P=vVE
\end{equation}
on the wall, by \eqref{eq:EPQ} and \eqref{eq:wallBC}. Let $R_+(t)=r_0+\ell x_+(t)$ be its radius. Let $r(t,\tau)$ and $\tau_w(t)$ be the solutions of
\begin{equation}\label{eq:LTB}
\begin{gathered}
r_{\tau\tau}=-\frac{x_+(t)}{r^2},\qquad r=R_+\ \text{ and }\ r_\tau=-\gamma v\sqrt{F(x_+)}\ \text{ at }\tau=\tau_w(t),\\
\tau_w'=\gamma(1+vV)e^\Phi,\qquad\tau_w(0)=0 .
\end{gathered}
\end{equation}
The outer stream is the solution of Lema\^itre, Tolman and Bondi \cite{Tolman1934,Bondi1947}
\begin{equation}\label{eq:stream}
g_+=-d\tau^2+\frac{r_t^2}{\gamma^2F(x_+)}\,dt^2+r^2d\Omega^2,\qquad u=\partial_\tau,\qquad\rho=\frac{x_+'}{4\pi r^2r_t}\qquad(\tau\le\tau_w(t)).
\end{equation}
Indeed $1+r_\tau^2-2x_+/r=\gamma^2F(x_+)$ at $\tau=\tau_w$, and hence for all $\tau$. The inner stream is defined in the same way with $x_-$, $R_-=r_0+\ell x_-$ and $r_\tau=+\gamma v\sqrt{F(x_-)}$; there $r_t<0$ and $x_-'<0$. For labels outside $[0,t_1]$ the mass does not depend on $t$ and $\rho=0$. There \eqref{eq:stream} is a part of the vacuum, in coordinates that are carried by freely falling observers.

\begin{lemma}\label{lem:walls}
On the outer wall the metrics $g_0$ and $g_+$ satisfy the conditions of Lemma~\textup{\ref{lem:match}} for all $t$, and the currents have the same flux through the wall, $g_0(J_0,\nu)=g_+(\rho u,\nu)$. There
\[
r_t=\gamma^2(V+v)\sqrt{F(x_+)}\,e^\Phi>0,\qquad\rho=\frac{EV}{\gamma^2(V+v)}\ge0 .
\]
The same holds on the inner wall with $|r_t|$.
\end{lemma}
\begin{proof}
On the wall $\frac{dR_+}{dt}=\ell x_+'=V\sqrt{F}e^\Phi$. So $r_t=\frac{dR_+}{dt}-r_\tau\tau_w'=\sqrt Fe^\Phi\big(V+\gamma^2v(1+vV)\big)$, which is the formula above, as $\gamma^2(1-v^2)=1$. The formula for $\rho$ follows from $x_+'=VEe^\Phi\sqrt F\,4\pi r^2$. In the body the wall has the unit tangent $\Gamma(e_0+Ve_1)$ and the normal $\nu=\Gamma(Ve_0+e_1)$, $\Gamma=(1-V^2)^{-1/2}$. Relative to the dust it has the velocity $V'=(V+v)/(1+vV)$ with the Lorentz factor $\Gamma'=\gamma\Gamma(1+vV)$: this is the composition of the velocities $V$ and $-v$, and the definition of $\tau_w'$ and the formula for $r_t$ say the same in the coordinates of the stream. So proper time on the wall is $\Gamma^{-1}e^\Phi dt$ on both sides. The radius and the mass $x_+$ agree by construction. The rest is
\[
T(\nu,\nu)=\Gamma^2(V^2E+P)=\Gamma^2EV(V+v)=\rho\,(\Gamma'V')^2,\qquad g(J_0,\nu)=-\Gamma Vy_0E=-\rho\,\Gamma'V' .
\]
Finally $\nu(r)=\Gamma\sqrt F>0$ in the body and $\nu(r)=\Gamma'(1-vV')\gamma\sqrt F>0$ in the stream. The inner wall is the mirror image.
\end{proof}

For $t\le0$ the lemma says that the sphere $m=x_*$ at rest separates two parts of the Schwarzschild metric of mass $x_*$, which fit together smoothly. The streams touch in the sphere $\Kc=\{t=0,\,m=x_*\}$, with the radius $r_*=r_0+\ell x_*$.

It remains to show that the layers of a stream do not cross on their way.

\begin{lemma}\label{lem:nocross}
There are $\tau_0>0$ and $c>0$ such that for small $\ell$ in both streams, for all labels in $[-\tau_0,t_1+\tau_0]$ and $-\tau_0\le\tau\le\tau_w(t)$: $|r_t|\ge c$ and $r\ge0.38\,r_0$. In the outer stream $r\ge r_0$, in the inner one $2x_-/r\le\frac12$.
\end{lemma}
\begin{proof}
All functions depend smoothly on $\ell$ on this compact set. So it is enough to prove the bounds with a margin for $\ell=0$, labels in $[0,t_1]$ and $\tau\ge-\tau_0$; for the outer stream we show that $r$ grows backwards in time at a positive rate, which gives $r\ge R_+\ge r_0$ also for small $\ell$. Then $e^\Phi=1$, $V=0$, $\tau_w=\gamma t$. We follow a layer backwards and use
\[
\theta=\frac{\tau_w-\tau}{r_0}\ge0,\qquad\varrho=\frac r{r_0},\qquad\zeta=|r_t|,\qquad s=\sqrt{F(x_\pm)}=s_\pm .
\]
For small $\tau_0$ we have $\theta\le\gamma t_1/r_0+\tau_0/r_0=2.1\,\gamma v+\tau_0/r_0$. Differentiating \eqref{eq:LTB} with respect to $t$ and using $s_\mp'=\pm\kappa^2a/v$ we find in both streams, as long as $\zeta\ge0$,
\begin{equation}\label{eq:zeta}
\zeta(0)=\gamma^2vs,\qquad\zeta_{\theta\theta}=-\frac{\kappa as}{v\varrho^2}+\frac{2\kappa x_\pm\zeta}{\varrho^3}\ge-\frac{\kappa as}{v\varrho^2},\qquad\zeta_\theta(0)=\mp\gamma\kappa(a+x_\pm).
\end{equation}

\emph{Outer stream.} Let $\theta=\gamma v\tilde\theta$, so $\tilde\theta\le2.15$. Backwards in time the layers move outwards, because $\varrho_\theta\ge\gamma v(s-\kappa x_+\tilde\theta)>0$ as long as $\varrho\ge1$. So $\varrho\ge1$, and with $\kappa x_+=\frac12(1-s^2)$
\[
\zeta\ge\gamma^2v\Big[s-\big(\kappa a+\tfrac12(1-s^2)\big)\tilde\theta-\tfrac12\kappa as\,\tilde\theta^2\Big].
\]
The bracket increases with $s$, and $s\ge1-2\epsilon\ge0.8$, $\kappa a\le0.054$. So it is at least $0.8-0.234\cdot2.15-0.0216\cdot2.15^2>0.19$.

\emph{Inner stream.} Here $\zeta_\theta(0)>0$ and $\sst\le s\le1$. Backwards the layers move inwards with $w=|\varrho_\theta|$, and
\[
w^2=\gamma^2s^2-1+\frac{1-s^2}\varrho\le\max\Big(\gamma^2-1,\ \frac1{\mu^2}-1+\frac{1-\sst^2}\varrho\Big)\le\max\Big(0.2625,\ 0.0227+\frac{0.19}\varrho\Big),
\]
because $w^2$ is linear in $s^2$, and because $\gamma^2-1$, $\mu^{-2}-1$ and $1-\sst^2$ increase with $\epsilon$; the numbers are the values at $\epsilon=\frac1{10}$, rounded up. A layer with this speed needs from $\varrho=1$ to $\varrho=0.39$ a time $\theta>1.084$, whereas $\theta\le2.1\,\gamma v+\tau_0/r_0<1.08$. So $\varrho>0.39$, $2x_-/r=(1-s^2)/\varrho<\frac12$, $w<w_0:=0.7141$ and $\varrho\ge1-w_0\theta$. With $\theta_1=1.08$ and $A=1-w_0\theta_1$
\[
\int_0^{\theta_1}\frac{\theta_1-\theta}{\varrho(\theta)^2}\,d\theta\le\frac{A-1-\ln A}{w_0^2}<1.39 .
\]
As $\kappa\le v^2$ by \eqref{eq:par}, and $a\le0.3$, \eqref{eq:zeta} gives $\zeta\ge\gamma^2vs\,(1-0.3\cdot1.39)>0.58\,\gamma^2vs$.

In both cases $\zeta$ stays above a positive bound as long as it is positive, so it never vanishes.
\end{proof}

\subsection{The initial data}\label{sec:data}
Let $0<\tau'<\tau_0$ be small. We choose $\Sigma$ as follows. In both streams it is the surface $\tau=-\tau'$. Between the streams spacetime is, before the contact, a part of the Schwarzschild metric of mass $x_*$, bounded by the innermost layer of the outer stream and the outermost layer of the inner stream, which meet in $\Kc$. For $\tau'\to0$, on the scale $\tau'$, this region tends to a wedge in the plane of Minkowski space between the lines $(\mathsf t,\mathsf x)=\gamma\theta'(-1,\pm v)$, $\theta'>0$, and the surfaces $\tau=-\tau'$ tend to straight lines of slope $\mp v$ through the points $\gamma\tau'(-1,\pm v)$. These lines meet at $\mathsf x=0$, $\mathsf t=-\tau'/\gamma<0$, before the contact. We round off the corner below this point. So for small $\tau'$ there is a smooth spacelike connection that lies before $\Kc$ and has nearly the slopes between $-v$ and $v$. Outside the outer stream and inside the inner one we continue $\Sigma$ in the Schwarzschild metric of mass $1$ and in flat space, and there we lower its slope smoothly to $0$. So $\Sigma$ is the static slice outside a ball, and a flat ball near the centre.

On $\Sigma$ the data are $C^\infty$, $\Sigma\cong\RR^3$ is complete, $\rho$ has compact support, and $2m<r$ everywhere, by Lemma~\ref{lem:nocross} and since $r_0>2$. Let $N$ be the unit vector tangent to $\Sigma$ that is normal to the spheres and points outwards. In the streams $N(r)=\gamma\sqrt F$, and elsewhere $N$ is a boosted static vector. So $N(r)>0$, and $r$ grows from $0$ to $\infty$ along $\Sigma$.

\section{Three averaged futures}\label{sec:futures}

After the sweep we use the time $\tau=t-t_1$. At $\tau=0$ the body is at rest with $(R,U,y)=(r_0,0,y_0)$ and $\chi=\chi_A(\ell)$. From now on the stress is given by a function $\vartheta(\tau)\in(0,1)$,
\begin{equation}\label{eq:theta}
\chi=(1-y)(1+\vartheta y),\qquad\text{so that}\quad\chi-(1-y)=(1-y)y\,\vartheta,\quad(1-y^2)-\chi=(1-y)y\,(1-\vartheta).
\end{equation}
Thus $\vartheta=0$ and $\vartheta=1$ are the two ends of the interval \eqref{eq:window}. By \eqref{eq:XAwindow} the body at rest has $\vartheta=\vartheta_A(\ell)$ with $0<\vartheta_A(\ell)<1$ for small $\ell$. The motion is the solution of the ordinary differential equation
\begin{equation}\label{eq:motion}
R'=U,\qquad U'=\alpha=z^2\,\ah(z,U^2,\chi/z,h),\qquad y'=\frac{U\chi y}R,\qquad z=\frac1R,\quad h=\frac{\ell y}{y_0},
\end{equation}
with the function $\ah$ of Lemma~\ref{lem:bvp}. By the uniqueness there, $\alpha=0$ in the state of rest with $\vartheta=\vartheta_A(\ell)$. So for $\vartheta\equiv\vartheta_A(\ell)$ the body stays at rest, and this is the average of $\Ac$. Where $U\ne0$ we can use $z$ instead of $\tau$; then $y$ solves an equation that does not contain $\ell$, and $U$ is given by the rest mass:
\begin{equation}\label{eq:yz}
\frac{dy}{dz}=-\frac{\chi y}z=-\frac{y(1-y)(1+\vartheta y)}z,\qquad U^2=\Uc_\ell(z,y),\qquad\frac{d(U^2)}{dz}=-\frac{2\alpha}{z^2}.
\end{equation}

\subsection{The limit of a thin body}
Let $\ell=0$. We consider the solutions with constant $\vartheta=0$ and $\vartheta=1$ that start from $z=\kappa$, $y=y_0$. We have $\mu_0=\mu$ and $N=\mu/y$. At the start $N=1/\sst$ and $W_-=1$, and by \eqref{eq:thin} and \eqref{eq:XA} we have $\alpha=\kappa(1-2\epsilon)(\chi-X_A)$ there.

\begin{lemma}\label{lem:thinmotions}
\begin{enumerate}
\item\label{thin:coll} \emph{Collapse.} For $\vartheta=0$, $W_->1$ for $\kappa<z\le\frac1{1.4}$, $W_-$ has positive slope at $z=\kappa$, and $zN^2<1.6$ in this interval. Moreover $W_-\le1.1182$ for $\kappa\le z\le\frac12$.
\item\label{thin:disp} \emph{Dispersal.} For $\vartheta=1$, $W_->1$ for $0\le z<\kappa$, and $W_-$ has negative slope at $z=\kappa$. At $z=0$ it is $1/\mu>1$. In this interval $zN^2\le\kappa/\sst^2<0.23$.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{thin:coll} For $\vartheta=0$ \eqref{eq:yz} gives $y=(1+\beta z)^{-1}$ with $\beta=\frac{1-y_0}{\kappa y_0}=\frac{1+\epsilon}{2y_0\sst}\in[\frac12,0.6867)$. So $N=\mu(1+\beta z)$, and by \eqref{eq:Wpm}
\[
W_-=\frac1{\mu(1+\beta z)}+\frac\mu2(z+\beta z^2)
\]
is strictly convex. At $z=\kappa$ we have $\alpha<0$, since $\chi=1-y_0<X_A$. So $W_-^2=1+U^2$ increases there by \eqref{eq:yz}, and by convexity $W_->1$ for $z>\kappa$. As $\mu\le1$, $zN^2\le\frac1{1.4}(1+\frac{0.6867}{1.4})^2<1.6$. By convexity $W_-\le\max(1,W_-(\frac12))$ on $[\kappa,\frac12]$, and $W_-(\frac12)=\frac1N+\frac N4$ with $N=\mu(1+\frac\beta2)\ge0.9888\cdot1.25=1.236$ and $N<1.35$. This expression decreases for $N<2$, so it is at most $1.1182$.

\ref{thin:disp} For $\vartheta=1$ \eqref{eq:yz} gives $y^{-2}-1=c_0^2z^2$ with $c_0^2=\frac{v^2}{\kappa^2y_0^2}=\frac{(1+\epsilon)(2+\epsilon)}{4\epsilon\,\sst\,y_0^2}\ge5$. At $z=\kappa$ we have $\alpha>0$, since $\chi=1-y_0^2>X_A$; so $W_-$ has negative slope. $N$ increases with $z$ from $\mu$ to $1/\sst$. If $N\le1$, $W_->1$ is clear for $N<1$, and for $N=1$ as $z>0$. Let $N>1$. By \eqref{eq:Wpm} the inequality $W_->1$ means $zN^2>2(N-1)$. As $c_0^2z^2=N^2/\mu^2-1$, this is $H(N)>0$ for
\[
H(q)=q^4\Big(\frac{q^2}{\mu^2}-1\Big)-4c_0^2(q-1)^2 .
\]
Here $H(1)>0$, and $H(1/\sst)=0$, because $W_-=1$ at $z=\kappa$. For $1\le q\le1/\sst\le\frac{10}9$ and $\mu\ge0.9888$ we have $H''=30q^4\mu^{-2}-12q^2-8c_0^2\le46.8-12-40<0$. So $H>0$ on $[1,1/\sst)$. The last claim holds as $zN^2$ increases with $z$.
\end{proof}

\subsection{The motions for small thickness}
For $\delta>0$ and numbers $0<\vartheta_1<\vartheta_2<1$ we choose $\vartheta=\vartheta_A(\ell)$ for $\tau\le T$ and constant for $\tau\ge T+\delta$, with the value $\vartheta_1$ for the average of $\Bc_T$ and $\vartheta_2$ for that of $\Cc_T$, smooth and strictly monotone between. It depends on $T$ only by a shift in $\tau$.

\begin{proposition}\label{prop:motions}
One can choose $\delta$, $\vartheta_1$ close to $0$ and $\vartheta_2$ close to $1$, and then $\ell_0>0$, such that for all $\ell\in(0,\ell_0)$ and $T\ge0$ the following holds.
\begin{enumerate}
\item\label{mot:coll} For $\Bc_T$ the solution of \eqref{eq:motion} satisfies $U<0$ for $\tau>T$ until the outer surface has the radius $\frac32$, at a finite time $\tau_E$.
\item\label{mot:disp} For $\Cc_T$ the solution exists for all $\tau$. $U>0$ for $\tau>T$, and $U\ge c$ for $\tau\ge T+1$. As $\tau\to\infty$, $U\to U_\infty:=(\mu_\ell^{-2}-1)^{1/2}>0$, and $|\alpha|+|Y|+\chi^2\le Cz^2$.
\item\label{mot:strict} In both cases, and for the body at rest, \eqref{eq:strict} holds for $0<m<1$, and on compact sets of times $X-(1-y)$ and $1-y^2-X$ are bounded below by a positive constant on $0\le m\le1$.
\item\label{mot:close} For small $\delta,\vartheta_1,1-\vartheta_2$ and $\ell$ the functions $y$ and $U^2$ of $z$ are uniformly close to those of Lemma~\textup{\ref{lem:thinmotions}}.
\end{enumerate}
\end{proposition}
\begin{proof}
We may take $T=0$. Constants $c,C>0$ do not depend on $\delta$ and $\ell$.

\step{The start.} Near the state of rest $\alpha$ is a smooth function of $(R,U^2,y,\vartheta,\ell)$ that vanishes at $(r_0,0,y_0,\vartheta_A(\ell),\ell)$. For $\ell=0$ we have $\partial\alpha/\partial\vartheta=\kappa(1-2\epsilon)(1-y_0)y_0>0$ by \eqref{eq:thin}, so $\partial\alpha/\partial\vartheta\ge2c$ for small $\ell$. Let $\xi(\tau)=|\vartheta(\tau)-\vartheta_A(\ell)|$, which does not decrease, and $D=|R-r_0|+|y-y_0|+U^2$. For $\tau\le\delta$ we have $|\alpha|\le C(\xi+D)$, $|U|\le\delta\sup|\alpha|$ and $D\le C\delta\sup|U|$, with the suprema up to the time $\tau$. For small $\delta$ this gives $D(\tau)\le C\delta^2\xi(\tau)$. So $\alpha$ has the sign of $\vartheta-\vartheta_A(\ell)$ and $|\alpha|\ge(2c-C\delta^2)\xi\ge c\,\xi$. Hence $U<0$ for $\Bc$, and $U>0$ for $\Cc$, on $(0,\delta]$.

\step{Later times.} At $\tau=\delta$ the solution is at a point $(z_1,y_1)$ within $C\delta^2$ of $(\kappa,y_0)$. From there we use \eqref{eq:yz} with the constant $\vartheta=\vartheta_1$ or $\vartheta_2$. For $\Bc$ the solution $y(z)$ tends in $C^1$ on $z_1\le z\le\frac1{1.4}$ to that of Lemma~\ref{lem:thinmotions}\ref{thin:coll} as $\delta,\vartheta_1\to0$. For $\Cc$ it tends to that of Lemma~\ref{lem:thinmotions}\ref{thin:disp} as $\delta\to0$, $\vartheta_2\to1$, uniformly on $0<z\le z_1$ and in $C^1$ for $z\ge\frac\kappa2$. Indeed, in the variable $\ln(1/z)$ the equation is autonomous, both solutions increase to $1$, so they are close to $1$ from some point on, and before this point the interval is compact. By \eqref{eq:Uell} and \eqref{eq:Wpm} the function $U^2=\Uc_\ell(z,y(z))$ tends in the same sense to $W_-^2-1$. By Lemma~\ref{lem:thinmotions} the limit is at least $c|z-\kappa|$, with slope of the right sign at $\kappa$. So near $\kappa$ the function $U^2$ is monotone and grows from its value at $z_1$, and away from $\kappa$ it is at least $c$. Therefore $U$ keeps its sign. This proves \ref{mot:close}.

In the case of $\Bc$ the variable $z$ reaches $\frac1{1.4}$ in finite time, and before that the outer surface has the radius $\frac32$. In the case of $\Cc$ we have $R\ge c\tau$ for large $\tau$, $y\to1$ and $U^2\to\Uc_\ell(0,1)=\mu_\ell^{-2}-1$. All this is a solution of \eqref{eq:motion} as long as $(z,U^2,\chi/z)$ stays in a compact set as in Lemma~\ref{lem:bvp}. $W_+$ is bounded below, because $zN^2<2$ holds with a margin by Lemma~\ref{lem:thinmotions}. It remains to bound $\chi/z$ for $\Cc$. By \eqref{eq:yz}
\[
\frac{d\ln(1-y)}{d\ln z}=y\,(1+\vartheta_2y).
\]
The right side is at most $1+\vartheta_2$, which gives the first inequality below. It is larger than $1$, since $y\ge y_1$ and $y_1(1+\vartheta_2y_1)>1$. So $1-y\le Cz$, and as the right side differs from $1+\vartheta_2$ by at most $3(1-y)$, integration gives the second inequality:
\begin{equation}\label{eq:decay}
c\,z^{1+\vartheta_2}\le1-y\le Cz^{1+\vartheta_2}\qquad(0<z\le z_1).
\end{equation}
Hence $\chi/z\le Cz^{\vartheta_2}$ is bounded. Lemma~\ref{lem:bvp} gives $|\alpha|+|Y|\le Cz^2$, and $\chi^2\le Cz^2$.

\step{Strictness.} By Lemma~\ref{lem:bvp} we have $Y>0$ for $0<m<1$, so $P>0$; $Q>0$ is clear. As $Y\ge0$, Lemma~\ref{lem:body}\ref{body:X} gives $X\ge\chi$, so $X-(1-y)\ge(1-y)y\vartheta>0$. The same formula and the bounds for $Y$ and $\chi$ give $X-\chi\le C\ell z^2$. For the body at rest and for $\Bc$ the number $(1-y^2)-\chi=(1-y)y(1-\vartheta)$ is bounded below, and $\ell$ is small. For $\Cc$ it is at least $c\,z^{1+\vartheta_2}\ge c'z^2$ by \eqref{eq:decay}, with $c'$ independent of $\ell$, and this is more than $2C\ell z^2$ for small $\ell$. This proves \ref{mot:strict}.
\end{proof}

The constants $\ell_0$ and $\delta$ do not depend on $T$, because the body at rest solves \eqref{eq:motion} for every $\ell$. The data on $\Sigma$ contain $\ell$, but neither $T$ nor any choice that is made after the sweep. So one set of data serves all futures. From now on $\delta,\vartheta_1,\vartheta_2$ and $\ell$ are fixed as in the proposition. We may take $\delta,\vartheta_1,1-\vartheta_2$ and $\ell$ as small as we like.

\subsection{The averaged spacetimes}\label{sec:avspaces}
The body is attached to flat space at $m=0$ and to the Schwarzschild metric of mass $1$ at $m=1$. By Lemma~\ref{lem:match} this is possible with a $C^{1,1}$ metric: the surfaces are orbits of $e_0$, so $\nu=e_1$ and $\nu(r)=W>0$, $T(\nu,\nu)=P=0$ on both sides, and the mass agrees. The orbit of a surface is determined in the vacuum by $r$ as a function of its proper time. For $\Bc_T$ this remains true for $r\le2$, where the outer surface enters the region $r<2$ of the extended Schwarzschild metric. The current $J_0$ is tangent to the surfaces.

So each averaged spacetime consists of an \emph{inner region}, which contains the inner stream and later the flat ball, of the \emph{middle region} $\Omega$, which is the open set between the walls for $0<t\le t_1$ and the interior of the body later, times the sphere, and of an \emph{outer region} with the outer stream and the Schwarzschild metric. Before the contact the two outer parts fit together smoothly at $r=r_*$. The metric is called $g_0$ everywhere.

Near a point of $\Kc$ this is to be read as follows. Let $\mathcal O$ be a neighbourhood of $\Kc$ in the spacetime of Lemma~\ref{lem:sweep}, extended a little beyond the walls and to $t<0$. The two walls $S_\pm=\{m=x_\pm(t)\}$ are smooth in $\mathcal O$; they coincide for $t\le0$. In Gaussian coordinates of $S_+$ the metric $g_+$ of the outer region, transported to the outer side of $S_+$, agrees with $g_0$ to first order. So we add there the difference, which is $C^{1,1}$ when extended by $0$, and do the same at $S_-$. The two changes have disjoint supports. The result is $C^{1,1}$ in $\mathcal O$. For $t<0$ it is the Schwarzschild metric of mass $x_*$ in Gaussian coordinates of the sphere at rest $r=r_*$, and smooth. Hence outside $\overline\Omega$ the averaged spacetimes are the classical $C^\infty$ solution.

Finally let $\Bc_T$ contain, of the outer region, only $r>\frac32$, of the body only $\tau<\tau_E$, and of the flat ball only the points from which the light ray into the past and outwards does not meet the inner surface at a time $\tau\ge\tau_E$. All spacetimes start at $\Sigma$.

\section{The exact spacetimes}\label{sec:exact}

\subsection{Construction}\label{sec:construction}
With the coordinates $(\tau,(1+m)\omega)$, $\omega$ in the unit sphere, $\Omega$ is an open subset of $\RR^4$. In $\Omega$ let $J_0=yEe_0$. By Lemmas~\ref{lem:window}, \ref{lem:body} and~\ref{lem:sweepstrict} and Proposition~\ref{prop:motions} the pair $(g_0,J_0)$ is a strict subsolution for dust on $\Omega$, with $n=(1-X)E$.

\step{Slices.} We cut $\Omega$ along slices of the body. For $\Ac$ we remove the slices $\{\tau=j\}$, $j=0,1,2,\dots$, for $\Bc_T$ and $\Cc_T$ those with $j\le T$. Let $\Omega'$ be what remains and $d$ the distance from the complement of $\Omega'$. The metric $g_0$ is smooth across the slices.

\step{Application of the theorem.} We apply Theorem~\ref{thm:flex} on each connected component of $\Omega'$ with
\begin{equation}\label{eq:eta}
\eta_0=\eta_1\min(1,d^2),
\end{equation}
where $\eta_1>0$ is a continuous function on the averaged spacetime. We take it so small that everything holds below that is said to hold ``for small $\eta_1$''; in particular, measured in the frame $e_a$ of $g_0$ and with a small constant $\eta>0$,
\begin{equation}\label{eq:etadecay}
|g-g_0|+|\nabla^{g_0}(g-g_0)|\le\eta\,e^{-\tau}\qquad\text{in the body}.
\end{equation}
The components before the slice $\tau=\lfloor T\rfloor$ are the same for $\Ac$, $\Bc_T$ and $\Cc_T$. There we use the same $\eta_1$ and the same exact solution. This is possible, and one spacetime $\Ac$ belongs to all $T$, because the conditions on $\eta_1$ in the body are of two kinds: conditions at a point, which contain only the averages near this point, and \eqref{eq:etadecay}, which does not contain $T$. Outside $\Omega'$ we keep $g_0$, and outside $\overline\Omega$ also the streams. We set $\rho=n$ in $\Omega'$.

\begin{proposition}\label{prop:solution}
$\Ac$, $\Bc_T$ and $\Cc_T$ with these $(g,\rho,u)$ are solutions in the sense of Definition~\textup{\ref{def:sol}}. The first equation of \eqref{eq:dust} holds at every point outside the walls, the surfaces of the body, and the slices. For given $T$ the three are equal outside the causal future of the slice $\{\tau=\lfloor T\rfloor\}$. Outside the causal future of $\Kc$ they are the classical $C^\infty$ solution.
\end{proposition}
\begin{proof}
\emph{Bounds at the boundary.} In the frame $e_a$, which belongs to $J_0$, $A_0=\diag\big(E-\frac{y^2E}{1-X},P,Q,Q\big)$ and $\tr A_0=\frac{E}{1-X}\,(y+1-X)(X-(1-y))$. Near every point of $\partial\Omega'$, $\Kc$ included, $E$ is bounded above and below, and by Lemma~\ref{lem:sweepstrict} and Proposition~\ref{prop:motions}\ref{mot:strict} so is $X-(1-y)$ below, and $1-X\ge y^2$. So \eqref{eq:bdcond} holds there. Theorem~\ref{thm:flex} gives bounded second derivatives of $g-g_0$ and a bounded $u$ near every point of $\partial\Omega'$. By Lemma~\ref{lem:ext} the difference $g-g_0$, extended by $0$, is $C^{1,1}$, also at $\Kc$, where $\Omega$ has a cusp, and at the edges of the slices. So $g\in C^{1,1}$, as $g_0$ is $C^{1,1}$. The equation holds in $\Omega'$ and outside $\overline\Omega$ at every point, hence almost everywhere.

\emph{Rest mass.} The current density $\sg\rho u$ is $\sgo J_0+\partial_b\beta^{ab}$ in $\Omega'$ and $\sgo\rho u$ of the streams outside. The current that is $J_0$ in $\Omega$ and $\rho u$ in the streams is bounded and smooth on each side of the walls and surfaces, and its fluxes on both sides agree (Lemma~\ref{lem:walls} and Section~\ref{sec:avspaces}). So it is conserved as a distribution outside the spheres $\Kc$ and those where walls and surfaces meet. These have codimension two, and a bounded current cannot have a source there. The remaining part is conserved by Lemma~\ref{lem:nolayer}, applied to $\Omega'$ and $|\beta|\le\eta_1d^2$.

\emph{Common parts.} Every point of $\overline\Omega$ can be reached from $\Kc$ by a curve that first follows a wall and then $e_0$. For small $\eta_1$ it is causal for $g$. So $\overline\Omega\subset J^+(\Kc)$, and outside $J^+(\Kc)$ only the smooth solution is left. In the same way, every point of the body with $\tau>\lfloor T\rfloor$ lies in the causal future of the slice. The surfaces of the bodies agree until then, and with them the flat ball and the vacuum outside the causal future of the slice.
\end{proof}

\subsection{Global hyperbolicity}\label{sec:gh}
\begin{proposition}\label{prop:gh}
For small $\eta_1$, $\Ac$, $\Bc_T$ and $\Cc_T$ are developments of the data on $\Sigma$. There is a continuous function $\That\ge0$, invariant under the rotations, that vanishes on $\Sigma$ and increases along every future causal curve, on compact sets at a rate that is bounded below with respect to the length in a Riemannian metric.
\end{proposition}
\begin{proof}
\emph{Reduction to a surface.} Let $\mathcal Q$ be the quotient of the spacetime by the rotations, a surface with the boundary lines $r=0$ and $\Sigma$, and let $\hat{\mathcal Q}$ be the surface that is obtained from two copies of it, glued along $r=0$. We think of $\mathcal Q$ as the right half of $\hat{\mathcal Q}$. A curve in $\hat{\mathcal Q}$ is called \emph{admissible} if it is locally Lipschitz continuous and future causal for $g_0$ outside $\Omega$, and if in $\Omega$ its tangent $p$ satisfies $|p^1|\le2p^0$, $p^0>0$, in the frame $e_0,e_1$. For small $\eta_1$ every future causal curve of $g$ projects to an admissible curve. The admissible directions at a point lie between two extreme ones, one to the right and one to the left: the null directions outside $\Omega$ and $e_0\pm2e_1$ in $\Omega$. The walls move with the speed $V=O(\ell)$ relative to $e_0$, and the surfaces are orbits of $e_0$. So curves with an extreme direction cross every boundary between two regions transversally, and always from the same side. The curve with an extreme direction that goes from $p\in\hat{\mathcal Q}$ into the past and to the right is called the \emph{right ray} of $p$, the one that goes into the past and to the left its \emph{left ray}.

\emph{The rays into the past reach $\Sigma$.} We claim that every right ray reaches $\Sigma$ after a finite length. It passes the regions in a fixed order: on the left half the outer region, the middle one, the inner one, and then on the right half the inner, the middle and the outer one. It is enough to see that it leaves each region after a finite length, unless it reaches $\Sigma$ before.
\begin{itemize}
\item The streams, the gap between them and the part of $\Omega$ before $\tau=0$ are relatively compact, and time decreases at a positive rate.
\item In the body the mass $m$ changes along the ray at a rate that is bounded below, by \eqref{eq:g0}.
\item In the flat ball it is a light ray, and until the time from which it starts the radius of the ball is bounded.
\item In the vacuum outside, on the right half, it is an ingoing light ray followed backwards. Along it $r\to\infty$ and the static time tends to $-\infty$, so it meets $\Sigma$, which is a static slice there.
\item In the vacuum outside, on the left half, it is an outgoing light ray followed backwards. For $r>2$ the radius decreases on it with the limit $2$, for $r=2$ it is constant, and for $r<2$ it increases with the limit $2$, all this as the advanced time tends to $-\infty$. The surface of the matter has a radius $\ge r_0$ at all times in $\Ac$ and $\Cc_T$ and at all early times in $\Bc_T$. So the ray meets it, unless it meets $\Sigma$ before.
\end{itemize}
By symmetry the same holds for left rays. In $\Bc_T$ the rays do not reach the edges where we cut off the spacetime at the end of Section~\ref{sec:avspaces}. In the vacuum with $\frac32<r<2$ the radius increases into the past in all directions. So the surface is met at a radius $>\frac32$, that is, before $\tau_E$. In the flat ball, with its time $t_F$, the condition is $t_F+r<\mathrm{const}$. It is preserved, and it holds on the inner surface before $\tau_E$, because $t_F+R$ increases there: its derivative is $W_-+U>0$.

\emph{The time function.} As $r$ increases along $\Sigma$, the signed radius identifies the boundary line of $\hat{\mathcal Q}$ with $\RR$. Let $\mathsf R(p)$ and $\mathsf L(p)\le\mathsf R(p)$ be the end points of the right and of the left ray of $p$, and $\That=\mathsf R-\mathsf L$. The extreme directions are smooth in each region up to its boundary, and transversal to the boundaries of the regions and to $\Sigma$. So on compact sets the flow along the right rays is bi-Lipschitz, also across these boundaries. Therefore $\mathsf R$ is locally Lipschitz continuous, and it is constant on every right ray. The left rays are transversal to the right rays. So two points of a left ray at a small distance $\delta$ lie on right rays that have at least the distance $c\,\delta$, and the end points of these on $\Sigma$ have at least the distance $c'\delta$, with constants $c,c'>0$ on compact sets. Hence on a left ray that is followed into the future $\mathsf R$ increases, on compact sets at a positive rate. In the same way $\mathsf L$ is constant on left rays and decreases on right rays that are followed into the future. Every future admissible direction is a combination of the future directions of the two rays with coefficients $\ge0$. So along every future admissible curve $\mathsf R$ does not decrease, $\mathsf L$ does not increase, and $\That$ increases, on compact sets at a positive rate. To see this also on the boundaries of the regions, note that in the closure of each region $\mathsf R$ is locally an increasing bi-Lipschitz function of a smooth function that is constant on the right rays; the same holds for $-\mathsf L$ and the left rays. So the rate can be computed for these smooth functions, region by region. Along the curve $\mathsf R$ and $\mathsf L$ are Lipschitz continuous, so almost all parameters are enough. Almost every parameter at which the curve lies on a boundary is a limit of other such parameters. If only these are used in the difference quotients, they can be computed in the closure of one region, in which the direction of the boundary is admissible. For a causal curve of $g$ this rate may refer to the length in the spacetime, because the part of a causal vector that is tangent to the spheres is bounded by the rest.

\emph{Compactness.} Let $K(p)=\{q:\mathsf L(p)\le\mathsf L(q),\ \mathsf R(q)\le\mathsf R(p)\}$. An admissible curve that ends at $p$ stays in $K(p)$. We show that $K(p)$ is compact. Let $q\in K(p)$. Then $\mathsf L(p)\le\mathsf R(q)\le\mathsf R(p)$. On the left ray of $p$ the function $\mathsf R$ takes all values between $\mathsf R(p)$ and $\mathsf L(p)$. So there is a point $p'$ on it with $\mathsf R(p')=\mathsf R(q)$. Then one of $q$, $p'$ lies on the right ray of the other, and $\mathsf L(q)\ge\mathsf L(p)=\mathsf L(p')$ says that it is $q$ that lies on the right ray of $p'$. So $K(p)$ is the union of the right rays of the points of the left ray of $p$. This is a compact family of compact arcs, so $K(p)$ is compact.

\emph{Conclusion.} Let $\mathfrak c$ be a causal curve of $g$ that goes from a point over $p$ into the past. It stays over $K(p)$, that is, in a compact set, and there $\That\ge0$ falls at a positive rate with respect to its length. So its length is finite, and it has an end point. If it is inextendible, the end point lies on $\Sigma$. The causal past of a point lies over $K(p)$ and its causal curves have bounded length, so it is compact by the limit curve theorem.
\end{proof}

A causal curve therefore meets a compact set only during a finite length, and it does not come back infinitely often: $\That$ is bounded on the set and grows by a fixed amount each time the curve leaves a slightly larger set and returns.

\section{Completeness, signals, and the black hole}\label{sec:global}

\subsection{Rest and dispersal: completeness}
\begin{proposition}\label{prop:complete}
For small $\eta_1$ every future causal geodesic of $\Ac$ and of $\Cc_T$ is complete to the future.
\end{proposition}
\begin{proof}
Let $\mathsf w$ be a smooth future timelike field, $p$ the tangent of a causal geodesic with the affine parameter $\sigma$, $\omega=-g(\mathsf w,p)$ and $\mathsf s$ the length in a smooth Riemannian metric. On a compact set $d\mathsf s/d\sigma$ lies between positive multiples of $\omega$, and $|d\omega/d\sigma|=|p^ap^b\nabla_a\mathsf w_b|\le C\omega^2$. So $|d\ln\omega/d\mathsf s|\le C$. On a part of finite length in a compact set the velocity is therefore bounded, and the geodesic can be continued, because its equation has locally Lipschitz continuous coefficients. Hence an inextendible geodesic has no end point, and Proposition~\ref{prop:gh} and its proof apply to it. In the same way a geodesic that stays in a compact set with bounded velocity can be continued as long as $\sigma$ is bounded.

So let $\mathfrak c$ be a future inextendible causal geodesic with an affine parameter $\sigma$, and $p=\dot{\mathfrak c}$. We show that late on $\mathfrak c$ the energies of $p$ relative to suitable fields are bounded. Then the rates $d\tau/d\sigma$, $dt_F/d\sigma$ and $dt_S/d\sigma$ are bounded, where $t_F$ is the time of the flat ball and $t_S$ the static time outside, and so is $|dr/d\sigma|$. If $\sigma$ were bounded, $\mathfrak c$ would stay in a compact set with bounded velocity, a contradiction. By the remark at the end of Section~\ref{sec:exact} the curve $\mathfrak c$ is late outside any given compact set. So late on it $\mathfrak c$ is only in the vacuum outside, and in the body and the ball after any given time.

\step{Rest.} In $\Ac$ the metric $g_0$ is static there. Its Killing field $\xi$ is $\partial_\tau$ in the body, $\partial_{t_F}$ in the ball and a constant multiple of $\partial_{t_S}$ outside; $-g_0(\xi,\xi)$ is bounded above and below by positive constants, because $r\ge r_0>2$ outside. Let $\mathsf E=-g(\xi,p)>0$. It is constant outside $\Omega$. In the body $\frac{d\mathsf E}{d\sigma}=-\frac12(\mathcal L_\xi g)(p,p)=-\frac12(\mathcal L_\xi(g-g_0))(p,p)$, which by \eqref{eq:etadecay} is at most $C\eta e^{-\tau}\mathsf E^2$ in absolute value, and $\frac{d\tau}{d\sigma}\ge c\,\mathsf E$. So $|\frac{d\ln\mathsf E}{d\tau}|\le C\eta e^{-\tau}$, and $\mathsf E$ is bounded.

\step{Dispersal.} In $\Cc_T$ we have $\int z^2d\tau<\infty$ by Proposition~\ref{prop:motions}\ref{mot:disp}. In the closed body let $\omega=-g_0(e_0,p)$.

(a) \emph{In the body.} By Lemma~\ref{lem:body}\ref{body:kin} $-p^ap^b\nabla_ae_{0b}\le|We^{-\Phi}\varphi|\,\omega^2$ for $g_0$ and causal $p$, since the expansions of $e_0$ are $0$ and $U/r>0$. Here $\varphi=\chi z-\partial_mY=O(z^2)$. For $g$ there is a further error $C\eta e^{-\tau}\omega^2$, and $\frac{d\tau}{d\sigma}\ge c\,\omega$. So $\frac{d\ln\omega}{d\tau}\le C(z^2+\eta e^{-\tau})$, which is integrable.

(b) \emph{Through the ball.} Let $\mathfrak c$ enter the ball at the time $\tau'$ of the inner surface and leave it at $\tau''$. In the ball $p=(p^0,\vec p)$ is constant, and on the surface $e_0=(W_-,U\hat x)$ with $W_-=\sqrt{1+U^2}$ and the unit vector $\hat x$. At $\tau'$ the geodesic is not faster outwards than the surface, $\hat x\cdot\vec p\le\frac U{W_-}p^0$, so $\omega'\ge p^0/W_-'$. At $\tau''$ it is not slower, so $\omega''\le p^0/W_-''$. Hence
\[
\frac{\omega''}{\omega'}\le\frac{W_-'}{W_-''}\le\exp\Big(C\int_{\tau'}^{\tau''}z^2d\tau\Big),
\]
because $|dW_-/d\tau|=|U\alpha|/W_-\le Cz^2$.

(c) \emph{Through the vacuum outside.} Let $\mathfrak c$ leave through the outer surface at $\tau'$ and come back at $\tau''$. Let $f=1-\frac2r$, let $\mathsf E=f\frac{dt_S}{d\sigma}$ be its constant energy, $p^r=\frac{dr}{d\sigma}$, $\mathsf m$ its rest mass and $\mathsf L$ its angular momentum. On the surface $\omega=(W_+\mathsf E-Up^r)/f$ with $W_+^2-U^2=f$. As $|p^r|\le\mathsf E$, $\omega'\ge c\,\mathsf E$. From $(p^r)^2=\mathsf E^2-f(\mathsf m^2+\mathsf L^2/r^2)$
\[
\frac{dp^r}{d\sigma}=-\frac{\mathsf m^2}{r^2}+\frac{\mathsf L^2}{r^3}\Big(1-\frac3r\Big)\ge-\frac{C\mathsf E^2}{r^2},
\]
as $r\ge r_0>3$. At every static time $r$ is larger on $\mathfrak c$ than on the surface, so the total decrease of $p^r$ is at most $C\mathsf E\int_{\tau'}^{\tau''}z^2d\tau$. On the surface $W_+$, $U$ and $f$ change by at most $C\int_{\tau'}^{\tau''}z^2d\tau$. So $\omega''\le\omega'\big(1+C\int_{\tau'}^{\tau''}z^2d\tau\big)$.

The time intervals in (a), (b) and (c) are disjoint. So all factors together are bounded, and $\omega$ is bounded in the body. By (b) and (c) $p^0\le C\omega'$ in the ball and $\mathsf E\le C\omega'$ outside are bounded, too; if $\mathfrak c$ does not return to the body, they are constant.
\end{proof}

\begin{proposition}\label{prop:signals}
For small $\eta_1$, a signal can be sent to infinity from every point of $\Ac$ and of $\Cc_T$. $\Ac$ and $\Cc_T$ contain no smooth achronal closed trapped surface.
\end{proposition}
\begin{proof}
From a given point follow the radial curve into the future and outwards that is a light ray outside $\Omega$ and has the speed $0.99$ relative to $e_0$ in $\Omega$. There it is timelike for $g$. It passes the regions from the inside to the outside. It leaves the streams, the gap and the part of $\Omega$ before $\tau=0$ in finite time, because they are relatively compact. In the ball it meets the inner surface, whose speed $U/W_-$ is $0$ or at most a constant $<1$. In the body $dm/d\tau$ is bounded below, so it arrives at the outer surface. There $r>r_0>2$, and from there the outgoing light ray of the Schwarzschild metric stays in the vacuum and reaches $\scri$.

For null vectors $k$ we have $\Ric(k,k)=8\pi\rho\,g(u,k)^2\ge0$ almost everywhere, and $\Sigma\cong\RR^3$ is a Cauchy surface that is not compact. By Penrose's theorem \cite{Penrose1965}, which holds for $C^{1,1}$ metrics \cite[Theorem~1.1]{KunzingerSteinbauerVickers2015}, a spacetime with these properties and a smooth achronal closed trapped surface is not future null complete. This contradicts Proposition~\ref{prop:complete}.
\end{proof}

\subsection{No trapped surface at the start}
\begin{lemma}\label{lem:notrapped}
$\Sigma$ contains no closed surface that is trapped to the future or to the past, whether spherical or not.
\end{lemma}
\begin{proof}
Let $\mathsf n$ be the future unit normal of $\Sigma$ and $N$ as in Section~\ref{sec:data}. We have $N(r)>0$ and $N(r)^2-\mathsf n(r)^2=1-\frac{2m}r>0$, so $N(r)\pm\mathsf n(r)>0$. Let $\mathcal S\subset\Sigma$ be a closed $C^2$ surface and $q$ a point of $\mathcal S$ with the largest $r$. There $\mathcal S$ touches the sphere through $q$ from inside. So its mean curvature with respect to $N$ is at least that of the sphere, while the trace of the second fundamental form of $\Sigma$ over the common tangent plane is the same. Hence the expansions of $\mathcal S$ at $q$ along $N\pm\mathsf n$ are at least those of the sphere, $\frac2r(N(r)\pm\mathsf n(r))>0$. For a surface that is trapped to the future (to the past) the expansion along $N+\mathsf n$ (along $N-\mathsf n$) would be negative.
\end{proof}

\subsection{Collapse: the black hole}
\begin{proposition}\label{prop:bh}
For small $\delta,\vartheta_1,\ell$ and $\eta_1$, and all $T\ge0$, the following holds in $\Bc_T$.
\begin{enumerate}
\item\label{bh:visible} From every point outside the causal future of the slice $\{\tau=T\}$ a signal can be sent to infinity.
\item\label{bh:region} In the outer region the black hole region is exactly $\{r\le2\}$. The spheres $r=\mathrm{const}<2$ there are trapped. The body lies in the black hole region from the time on at which its outer surface has the radius $2$.
\item\label{bh:ext} Let $\mathcal N\supset\Bc_T$ be a globally hyperbolic spacetime with the Cauchy surface $\Sigma$ and a $C^{1,1}$ metric. From the points of $\mathcal N\setminus\Bc_T$ after $\Sigma$ no signal reaches $\scri$, and for the points of $\Bc_T$ nothing changes. If $\Ric(k,k)\ge0$ for null $k$, $\mathcal N$ is not future null complete.
\item\label{bh:scri} $\scri$ is complete, a neighbourhood of it is exactly a part of the Schwarzschild metric of mass $1$, and the parts $r>r_0+\ell$ of $\Ac$ and $\Bc_T$ outside the matter are isometric.
\end{enumerate}
\end{proposition}
\begin{proof}
\ref{bh:visible} \emph{In the outer region} we have $r>2$ at such points: the outgoing light ray through a point with $r\le2$, followed backwards, meets the surface of the matter where its radius is at most $2$, hence after $\tau=T$. The outgoing light ray reaches $\scri$. \emph{In the streams, the gap and $\Omega$ up to the time $\tau=T$} follow the curve in the proof of Proposition~\ref{prop:signals}. It crosses the thin body within a time $O(\ell)$ and leaves it at a radius close to $r_0$.

\emph{In the flat ball} let $t_F=0$ be its time at the inner surface at $\tau=T$. The point lies outside the causal future of the slice, so $t_F<r_0-r$. The outgoing light ray satisfies $t_F-r=\mathrm{const}<r_0$ and meets the inner surface at a time $t_F\le r_0+R$, where $R$ is the radius of the surface then. If the ray meets the surface at $t_F\le0$, the collapse has not begun, and we are in the case before. Let it meet the surface at a time $t_F>0$. As long as $R\ge2$ we have $W_-\le1.1182$ in the limit of Lemma~\ref{lem:thinmotions}\ref{thin:coll}, and the speed of the surface in the ball is
\[
\frac{|U|}{W_-}=\big(1-W_-^{-2}\big)^{1/2}<0.448 .
\]
By Proposition~\ref{prop:motions}\ref{mot:close} the last inequality also holds for the actual motion. If $R\ge2$ up to the meeting, then $R\ge r_0-0.448\,(r_0+R)$, so $R\ge\frac{0.552}{1.448}\,r_0>2.1$. Otherwise the surface has reached $R=2$ before, at a time $t_F$ with $\frac{r_0-2}{0.448}\le t_F\le r_0+2$, which is impossible for $r_0\ge\frac{50}9$. So the ray enters the body where $R>2.1$, and it leaves the body, after a time $O(\ell)$, at a radius $r>2$. From there light reaches $\scri$. The same estimate shows that all these points of the ball belong to $\Bc_T$, because the surface needs a longer time than $r_0$ to reach $R=2$.

\ref{bh:region} From a point with $r>2$ in the outer region the outgoing light ray reaches $\scri$. Let $r\le2$. In the outer region $r$ does not increase along causal curves from there. If such a curve enters the body, it does so where the outer surface has a radius $\le2$, and if it comes out again, it does so later and at a smaller radius. So it never reaches $r>2$ outside the body. The same holds for curves that start in the body when its surface has a radius $\le2$. For $r<2$ both families of light rays that are orthogonal to the sphere have decreasing $r$.

\ref{bh:ext} Let $q\in\Bc_T$. A causal curve of $\mathcal N$ that goes from $q$ into the past stays in $\Bc_T$ until it meets $\Sigma$; otherwise its part in $\Bc_T$ would be inextendible to the past in $\Bc_T$ and would not meet $\Sigma$. We apply this to points $q\in\Bc_T$ near $\scri$. Every causal curve in $\mathcal N$ that arrives at $q$ from a point after $\Sigma$ can be continued into the past to $\Sigma$, so it lies in $\Bc_T$. This is the first statement. A sphere $r=\mathrm{const}<2$ in the outer region is a closed trapped surface. It is achronal in $\mathcal N$, because a timelike curve between two of its points would lie in $\Bc_T$, and $\That$ has the same value at both. The second statement is again Penrose's theorem.

\ref{bh:scri} The outer region contains the Schwarzschild metric for $r>r_0+\ell$ at all later static times, together with the outer stream. In $\Ac$ and $\Bc_T$ these are the same.
\end{proof}

In the limit of Lemma~\ref{lem:thinmotions}, for $r_0=\frac{50}9$ and $\vartheta_1\to0$, the horizon starts at the centre $40.9M$ after the end of the rest, in the time of the ball, and the surface passes $r=2M$ after $42.6M$ of its proper time (numerical integration of \eqref{eq:motion} with $\ell=0$). For $\vartheta_1=0.05$ the second time is $49.4M$.

\subsection{Proof of the main theorems}
Theorem~\ref{thm:A} is the case $r_0=\frac{50}9$ of Theorem~\ref{thm:B}, with integer $T$. The data were constructed in Section~\ref{sec:data}. They depend on $r_0$, $\ell$, $b$ and $\tau'$ and not on what happens after the sweep, so they are the same for all futures. Lemma~\ref{lem:notrapped} says that they contain no trapped surface. Every layer of a stream meets the matter at rest with the speed $v$, by \eqref{eq:LTB}; at $\Kc$ this is the speed relative to an observer at constant $r$. Propositions~\ref{prop:solution} and~\ref{prop:gh} give the developments, the equations and the common parts. Item \ref{B:rest} is the construction, together with Propositions~\ref{prop:complete} and~\ref{prop:signals}. Item \ref{B:coll} follows from Propositions~\ref{prop:motions}\ref{mot:coll} and~\ref{prop:bh}, item \ref{B:disp} from Propositions~\ref{prop:motions}\ref{mot:disp}, \ref{prop:complete} and~\ref{prop:signals}, since $\mu_\ell\to\mu$ by \eqref{eq:mul} and \eqref{eq:Wpm}, and since the matter is slower than light, so that a neighbourhood of $\scri$ is a part of the Schwarzschild metric. Item \ref{B:out} is Proposition~\ref{prop:bh}\ref{bh:scri} and the construction. In $\Bc_T$ the density is bounded, because the radius of the body stays above $1.4$. Item \ref{B:iso} is Proposition~\ref{prop:iso} below. \qed

\section{What the contact changes}\label{sec:lost}

\subsection{The futures are different spacetimes}
\begin{proposition}\label{prop:iso}
No two of the spacetimes $\Ac$, $\Bc_T$, $\Cc_T$, $T\ge0$, are isometric. No two of them can be embedded isometrically into one spacetime with a $C^{1,1}$ metric such that the embeddings agree near $\Sigma$.
\end{proposition}
\begin{proof}
\emph{Isometries of $C^{1,1}$ metrics are of class $C^2$.} Let $\phi$ be a $C^1$ diffeomorphism that maps one $C^{1,1}$ metric to another. Timelike geodesics of such metrics are locally the unique curves of greatest proper time \cite{Minguzzi2015}, so $\phi$ maps them to timelike geodesics. In coordinates this gives $\phi(q+h)=\phi(q)+d\phi_q(h)+O(|h|^2)$, locally uniformly in $q$ and in $h$ from a closed convex cone of timelike directions. For $h,h'$ in the cone with $|h'|=|h|$ we compute $\phi(q+h+h')$ from $q$ and from $q+h$ and compare: $(d\phi_{q+h}-d\phi_q)(h')=O(|h|^2)$. As the cone has interior points, $d\phi$ is locally Lipschitz continuous. So the transformation law of the Christoffel symbols, which expresses $\partial^2\phi$ by $\phi$, $d\phi$ and the Christoffel symbols of the two metrics, holds almost everywhere. Its right side is continuous, hence $\phi\in C^2$.

\emph{No two are isometric.} An isometry maps the curvature to the curvature almost everywhere. So it maps the largest open flat subset of the interior of one spacetime to that of the other. This subset is the flat region $\Fc$ inside the matter, because elsewhere $\rho>0$ or the metric is a Schwarzschild metric of positive mass. $\Fc$ is a connected part of Minkowski space, with the centre $r=0$, its time $t_F$, which we normalise to $0$ at the end of the sweep, and the timelike edge $r=\mathfrak e(t_F)$. On $\Fc$ the isometry is a Poincar\'e transformation $\Lambda$, and it maps edge to edge, because the edge is the boundary of $\Fc$ in the interior of the spacetime.

For $t_F<0$ the edge is the last layer of the inner stream, $\mathfrak e=r_0+vt_F$. For $0\le t_F\le T$ it is the surface of the body at rest, $\mathfrak e=r_0$ (with $T=\infty$ for $\Ac$). After that $\mathfrak e$ is smooth and strictly monotone by Proposition~\ref{prop:motions}, decreasing in $\Bc_T$ and increasing in $\Cc_T$. So the edge is $C^1$ except at the sphere $\{t_F=0,\,r=r_0\}$. $\Lambda$ preserves this sphere. So it is a rotation or reflection about the centre, combined with $t_F\mapsto\pm t_F$. The one-sided slopes at the sphere are $v$ before and $0$ after it, so the sign is $+$. Therefore the functions $\mathfrak e$ of the two spacetimes are equal for $t_F\ge0$, and they determine the type and $T$.

\emph{No common extension.} Let $i_1,i_2$ be such embeddings of two of the spacetimes, with the edges $\mathfrak e_1,\mathfrak e_2$. For a given type $\mathfrak e$ depends on $T$ only by a shift after the end of the rest. So for one of the two orders $\mathfrak e_1=\mathfrak e_2$ up to a time $T_1$ and $\mathfrak e_1<\mathfrak e_2$ after it. For small $s>0$ let $D$ be the set of points of the flat region after $\Sigma$ with $r<\mathfrak e_1(t_F)$ and $t_F<T_1+s$. It lies in the flat regions of both spacetimes. In the flat region $\Sigma$ is a graph over the ball on which $t_F$ does not decrease with $r$. So every point of $D$ can be moved at constant $t_F$ to the centre without leaving $D$, and $D$ is connected.

The set of points of $D$ at which $i_1=i_2$ and $di_1=di_2$ is closed in $D$. It is open, because geodesics of $C^{1,1}$ metrics are determined by their initial values, and those that start at a point fill a neighbourhood of it. It is not empty, because the embeddings agree near $\Sigma$. So $i_1=i_2$ on $D$, and by continuity also at a point $e$ of the edge $r=\mathfrak e_1$ with $T_1<t_F<T_1+s$. In the first spacetime every neighbourhood of $e$ contains a set of positive measure on which the scalar curvature $8\pi\rho$ is positive. In the second one $e$ is an interior point of the flat region. As $i_1$ and $i_2$ are open maps, the point $i_1(e)=i_2(e)$ has a neighbourhood in which the scalar curvature vanishes almost everywhere and contains, arbitrarily close to this point, sets of positive measure on which it is positive. This is a contradiction.
\end{proof}

The waiting time is therefore a property of the spacetime, and the data do not contain it.

\subsection{No free fall}
The geodesic flow on the bundle of future unit timelike vectors is generated by the vector field $\mathsf X=q^a\partial_{x^a}-\Gamma^c_{ab}q^aq^b\partial_{q^c}$, which is locally Lipschitz continuous for $g\in C^{1,1}$. We say that dust $(\rho,u)$ is \emph{in free fall} if its rest mass is carried by geodesics, that is, if the measure $\mathsf f=\rho\,dV_g\otimes\delta_{u(x)}$ satisfies the Vlasov equation $\int\mathsf X(\Phi)\,d\mathsf f=0$ for all $C^1$ functions $\Phi$ of compact support. For smooth dust this is equivalent to \eqref{eq:dust}. For less regular velocities it is stronger: \eqref{eq:dust} fixes only two moments of $\mathsf f$.

\begin{proposition}\label{prop:nofree}
Let $\mathcal O$ be a neighbourhood of a point $p\in\Kc$, $S_0\supset\Kc\cap\mathcal O$ a smooth spacelike hypersurface, and $g$ a $C^{1,1}$ metric on $\mathcal O$ that is equal to the classical solution before $S_0$. Let $G^{ab}=8\pi\rho u^au^b$ almost everywhere with measurable $\rho\ge0$ and $u$. Then the dust is not in free fall in $\mathcal O$.
\end{proposition}
\begin{proof}
Let $\mathsf t$ be a smooth time function near $p$ with $S_0=\{\mathsf t=0\}$. As $G$ is locally bounded, so is $\rho(u^{\mathsf t})^2$, and $\mathsf f$ is a Radon measure. Suppose that the Vlasov equation holds.

\emph{Then $\mathsf f$ is invariant under the local flow $\phi_\sigma$ of $\mathsf X$.} For $\Phi\in C^1_c$ the function $\Phi_\sigma=\Phi\circ\phi_\sigma$ is Lipschitz continuous, and $\mathsf X(\Phi_\sigma)=(\mathsf X\Phi)\circ\phi_\sigma$ is continuous. For mollifications $(\Phi_\sigma)_\iota$, $\iota\to0$, $\mathsf X((\Phi_\sigma)_\iota)$ converges to $\mathsf X(\Phi_\sigma)$ uniformly, because the commutator of a Lipschitz vector field with a mollification, applied to a Lipschitz function, is $O(\iota)$. So $\frac d{d\sigma}\int\Phi_\sigma\,d\mathsf f=\int\mathsf X(\Phi_\sigma)\,d\mathsf f=0$.

\emph{Two families of geodesics.} On $S_0$ near $p$ the inner stream fills one side of $\Kc$ and the outer stream the other side, both with positive density away from $\Kc$. Their velocities extend to smooth fields $u_1,u_2$ near $p$. Let $x$ be a coordinate that vanishes on $\Kc$ and is negative in the inner stream, and let $v_1>v_2$ be the coordinate speeds $dx/d\mathsf t$ of the two streams at $p$. The geodesics of $g$ from $x'\in S_0$ with the velocity $u_i(x')$ define for small $\mathsf t>0$ a bi-Lipschitz map of $S_0$ to the surface at the time $\mathsf t$. Let $z$ be the point at the time $\mathsf t$ with $x=\frac{\mathsf t}2(v_1+v_2)$ and the angles of $p$. The geodesic of the family $i$ through $z$ starts at $x=\mp\frac{\mathsf t}2(v_1-v_2)+O(\mathsf t^2)$, that is, inside stream $i$. So there are a ball $B$ around $z$ that is covered by both families, with velocities $U_1\ne U_2$, and disjoint open sets $V_1,V_2$ of unit vectors with $U_i\in V_i$ on $B$, if $B$ is small.

\emph{Contradiction.} Let $B'\subset B$ have positive measure and $A_i=\{(x,U_i(x)):x\in B'\}$. For a suitable $\sigma>0$ the map $\phi_{-\sigma}$ takes $A_i$ to vectors $(x',u_i(x'))$ in stream $i$ before $S_0$, where the points $x'$ form a set of positive measure. There $\rho>0$ and the velocity is $u_i$. So $\mathsf f(A_i)=\mathsf f(\phi_{-\sigma}A_i)>0$, and $u=U_i\in V_i$ on a part of $B'$ of positive measure. As $B'$ is arbitrary, $u\in V_i$ almost everywhere in $B$, for $i=1$ and for $i=2$. This is impossible.
\end{proof}

In particular the dust in $\Ac$, $\Bc_T$ and $\Cc_T$ is not in free fall near any point of $\Kc$. The reason is that $u$ is only continuous in $\Omega$. For a differentiable velocity \eqref{eq:dust} gives $u^a\nabla_au^b=0$ by the product rule, and this rule is not available here. What remains is the exact balance of energy, momentum and rest mass in every region.

\subsection{No spherical symmetry}
\begin{proposition}\label{prop:nosym}
Let $\mathcal O$ be a neighbourhood of $\Kc$ and $S_0\supset\Kc$ a smooth spacelike hypersurface, both invariant under the rotations. There is no spherically symmetric $C^{1,1}$ metric $g$ on $\mathcal O$ that is equal to the classical solution before $S_0$ and satisfies $G^{ab}=8\pi\rho u^au^b$ almost everywhere and $\nabla_a(\rho u^a)=0$ with measurable $\rho\ge0$ and future unit timelike $u$.
\end{proposition}
\begin{proof}
Suppose there is one, $g=\qg_{AB}dx^Adx^B+r^2d\Omega^2$, with coordinates $(\mathsf t,x)$ in which $S_0=\{\mathsf t=0\}$, $\Kc=\{(0,0)\}$, and the inner stream is in $x<0$ at $\mathsf t=0$. The part of $\rho u^au^b$ tangent to the spheres is a multiple of the metric of the sphere, and its rank is at most one. So it is $0$, and $u$ is radial where $\rho>0$. As before $\rho(u^{\mathsf t})^2$ is locally bounded. Let $j=r^2\sqrt{|\qg|}\,\rho u^{\mathsf t}\ge0$ and $\mathsf v=u^x/u^{\mathsf t}$; both are bounded.

\emph{Labels of the particles.} Since $\partial_{\mathsf t}j+\partial_x(j\mathsf v)=0$, there is a Lipschitz function $A(\mathsf t,x)$ with $A_x=j$, $A_{\mathsf t}=-j\mathsf v$, $A(0,0)=0$. $A(\mathsf t,\cdot)$ does not decrease, and $A(0,\cdot)$ increases strictly near $x=0$, since the density of the streams is positive for $x\ne0$. Let $\Xi(\mathsf t,a)=\inf\{x:A(\mathsf t,x)>a\}$ for small $|\mathsf t|,|a|$. This is the position of the particle $a$. It does not decrease in $a$, and $\int fj\,dx=\int f(\Xi(\mathsf t,a))\,da$. A hat denotes composition with $\Xi$.

\emph{The particles move on geodesics.} Let $\psi(\mathsf t,a)$ be smooth with small support. The functions $\phi=\psi(\mathsf t,A(\mathsf t,x))$ and $x\phi$ are Lipschitz continuous with compact support, and $(\partial_{\mathsf t}+\mathsf v\partial_x)\phi=\psi_{\mathsf t}(\mathsf t,A)$ almost everywhere. We use $x\phi$ as a test function in the conservation of rest mass and $\phi$ in $\partial_a(\sg T^a{}_x)=\frac12\sg T^{cd}\partial_xg_{cd}$, which holds for $C^{1,1}$ metrics:
\[
\iint(\Xi\,\psi_{\mathsf t}+\hat{\mathsf v}\,\psi)\,da\,d\mathsf t=0,\qquad\iint(\hat u_x\,\psi_{\mathsf t}+\hat f\psi)\,da\,d\mathsf t=0,\qquad f=\frac{\partial_xg_{cd}\,u^cu^d}{2u^{\mathsf t}} .
\]
$\hat u_x$ and $\hat f$ are integrable, because $j|u_x|$ and $j|f|$ are bounded. So for almost every $a$ the functions $\Xi(\cdot,a)$ and $\hat u_x(\cdot,a)$ are absolutely continuous with the derivatives $\hat{\mathsf v}$ and $\hat f$. This is the equation of radial timelike geodesics, whose right side is Lipschitz continuous. For $\mathsf t<0$ these curves are the flow lines of the two streams. So for $\mathsf t\ge0$ the particle $a$ moves on the geodesic that starts at $\Xi(0,a)$ with the velocity of its stream.

\emph{They would have to cross.} For $a_-<0<a_+$ let $D(\mathsf t)=\Xi(\mathsf t,a_+)-\Xi(\mathsf t,a_-)$. The inner stream is faster to the right than the outer one. So $D'\le-c<0$ on an interval $[0,\mathsf t_2]$ that does not depend on $a_\pm$, while $D(0)$ is as small as we like. Hence $D<0$ soon after $\mathsf t=0$. But $\Xi$ does not decrease in $a$.
\end{proof}

\subsection{The fine motion}
We describe the motion that supports the body. Let $u_\perp$ be the part of $u$ tangent to the spheres and $\Gamma=-g_0(u,e_0)$ the Lorentz factor relative to the mean motion, both in $\Omega$ and with respect to $g_0$.

\begin{proposition}\label{prop:fine}
Consider exact solutions as in Section~\textup{\ref{sec:construction}} with $\sup\eta_1\to0$, for fixed averages.
\begin{enumerate}
\item\label{fine:perp} $\rho|u_\perp|^2\to2Q$ on $\Omega'$ in the sense of distributions. For small $\eta_1$ the metrics are not invariant under the rotations, neither between the walls nor in the body.
\item\label{fine:fast} For every open set $\mathcal O\ne\emptyset$ with compact closure in $\Omega'$
\begin{equation}\label{eq:fast}
\liminf\ \sup_{\mathcal O}\Gamma\ \ge\ \sup_{\mathcal O}\,\frac{1-y}{X-(1-y)} .
\end{equation}
\end{enumerate}
\end{proposition}
\begin{proof}
$T[g]$ is linear in $\partial^2g$ with coefficients that depend on $g$, plus an expression in $g$ and $\partial g$. As $g\to g_0$ in $C^1$ on compact sets, one integration by parts shows $\rho uu=T[g]\to T[g_0]$ in the sense of distributions; likewise $\rho u\to J_0$ by Theorem~\ref{thm:flex}, and $\rho=(1-X)E$ is fixed.

\ref{fine:perp} The first claim is the angular part of this convergence. If $g$ is invariant under the rotations on one of the sets, so are $T[g]$ and $u$. Then $u$ is invariant under the rotations about the axis through the point considered, so $u_\perp=0$. This contradicts the first claim for small $\eta_1$, because $Q>0$.

\ref{fine:fast} We may assume that $\Gamma$ is bounded on $\mathcal O$ along the sequence considered. Then $\Gamma\ge1-o(1)$. For every smooth $\psi\ge0$ with compact support in $\mathcal O$
\[
\int\psi\rho\Gamma\,dV\to\int\psi yE\,dV,\qquad\int\psi\rho\Gamma^2\,dV\to\int\psi E\,dV,
\]
so $\int\psi\rho(\Gamma-1)^2dV\to\int\psi(2-2y-X)E\,dV$ and $\int\psi\rho(\Gamma-1)dV\to\int\psi(X-1+y)E\,dV$. On the other hand $(\Gamma-1)^2\le(\sup_{\mathcal O}\Gamma-1)(\Gamma-1)+o(1)$. If $\psi$ concentrates at a point, this gives $\liminf\sup_{\mathcal O}\Gamma\ge1+\frac{2-2y-X}{X-(1-y)}$, which is \eqref{eq:fast}.
\end{proof}

In the body at rest and for $\ell\to0$ we have $2Q/E\to X_A=\frac\epsilon{1-2\epsilon}$, which is $\frac18$ for $r_0=\frac{50}9M$. So on average one eighth of the energy density appears as flux of tangential momentum, whereas in the streams $u_\perp=0$. The bound \eqref{eq:fast} becomes
\begin{equation}\label{eq:fastrest}
\Gamma\ \ge\ \frac{1-y_0}{X_A-(1-y_0)}=\frac{(1+\epsilon)(1-2\epsilon)}{\epsilon(1+2\epsilon)} .
\end{equation}
Table~\ref{tab:numbers} lists some values. The averages allow that the fast part is small. If, for example, only the values $\Gamma=1$ and $\Gamma=7.33$ occurred for $r_0=\frac{50}9M$, then $2\%$ of the rest mass would be fast and carry $13\%$ of the energy, and the rest would not move. Large factors are the price for a rest mass below $M$. For a thin body at rest with rest mass at most $M$ we have $y\le\sst$, and \eqref{eq:fast} is at least $\frac{1-2\epsilon}{2\epsilon}$, about $r_0/M$ for large $r_0$. The reason is simple. To hold a shell of large radius $r_0$, tangential motion with the kinetic energy $\frac{M^2}{4r_0}$ is enough, but the binding energy is compensated only by $\frac{M^2}{2r_0}$. More energy with the same stress is possible only if it sits in few fast particles.

\begin{table}[t]
\small
\setlength{\tabcolsep}{6pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lccc@{}}
\toprule
radius $r_0$ of the body & $\frac{50}9M$ & $10M$ & $100M$\\
\midrule
speed $v$ of the streams at the contact & $0.456$ & $0.329$ & $0.100$\\
rest mass, in units of $M$ & $0.98889$ & $0.99706$ & $0.99997$\\
$2Q/E$ in the body at rest & $0.125$ & $0.059$ & $0.0051$\\
largest Lorentz factor in the body at rest, at least & $7.3$ & $16.1$ & $196$\\
final value of $dR/d\tau$ after dispersal & $0.150$ & $0.077$ & $0.0071$\\
\bottomrule
\end{tabular}
\medskip
\caption{Examples in the limit of a thin body.}\label{tab:numbers}
\end{table}

\section{Discussion}\label{sec:discussion}

\subsection{What the usual rules give}\label{sec:rules}
Two rules are commonly added to the equations when streams of dust meet. We apply them to our data, in the limit of thin shells.

\emph{Free passage.} Every particle moves on a geodesic of the common field, and there are two velocities at one point. This is the Einstein--Vlasov system for these data. We computed it for two streams of up to $2000$ layers each (floating point arithmetic, total mass constant to $10^{-5}$ for $r_0=\frac{50}9M$ and to $2\cdot10^{-4}$ for $r_0=10M$). The outer stream passes through the inner one, falls towards the centre and forms a horizon. When the largest value of $2m/r$ reaches $0.98$, the mass inside is $0.54M$ for $r_0=\frac{50}9M$ and $0.52M$ for $r_0=10M$, and the other stream is outside and moves outwards.

\emph{Sticking.} The streams merge to a thin shell of dust without stress. This is a surface layer, and it is not a solution in our sense. We computed its motion from the balance of mass, energy and momentum between the shell and the streams that it collects (floating point arithmetic, with the function $b$ of Figure~\ref{fig:futures}). When the last layer arrives, the shell is already falling. For $r_0=\frac{50}9M$ this happens $5.7M$ after the contact, in the proper time of the shell, at the radius $5.4M$ and with $dR/d\tau=-0.078$; the proper mass is then $1.111M$, and the shell passes $r=2M$ after $18.9M$. For $r_0=10M$ these five numbers are $7.1M$, $9.93M$, $-0.028$, $1.056M$ and $48.0M$. The proper mass is larger than $M$, because it contains the heat of the collision. It stays constant, and by \eqref{eq:Wpm} with constant $N>1$ the speed of the shell increases while it falls. So a black hole of mass $M$ forms.

Both rules thus lead to a black hole, though not to the same one. Neither gives $\Ac$, $\Cc_T$ or a free waiting time. The equations of dust contain neither rule. What they lack is a statement about the scales that are not resolved, and Theorem~\ref{thm:B} shows how much depends on it: all of the mass may stay, all of it may disappear, or all of it may leave.

\subsection{More futures}
The bodies of Theorem~\ref{thm:B} have a little more energy than rest mass. This is necessary for $\Cc_T$, because $M=\mu_\ell(1+U_\infty^2)^{1/2}$, but not for the other two.

\begin{proposition}[bound bodies]\label{prop:bound}
For $r_0=\frac{50}9M$ and small $\ell$ there are data as in Theorem~\textup{\ref{thm:B}}, now with $y_0=0.902$, whose rest mass tends to $1.0022M$ for $\ell\to0$ and which have the futures $\Ac$ and $\Bc_T$ for all $T\ge0$.
\end{proposition}
\begin{proof}
The construction of $\Ac$ and $\Bc_T$ uses the special value of $y_0$ only in the estimates of Lemmas~\ref{lem:sweepstrict}, \ref{lem:nocross} and~\ref{lem:thinmotions}\ref{thin:coll}. We take $t_1=0.99\,r_0$. The mean of $a$ is $\frac{v}{2\sst\cdot0.99}=0.2423$, so $a\le0.25$ is possible. We have $1-y_0=0.098$, $1-y_0^2=0.1863\ldots$, $v=0.4317\ldots$

\emph{Lemma~\ref{lem:sweepstrict}:} $\chi\ge\frac12(\sst^{-2}-1)>0.117$ and $\chi\le\frac{0.545}{0.8}-\frac12=0.18125$, both inside the interval, and so is $X_A=\frac18$. \emph{Lemma~\ref{lem:nocross}:} now $\theta\le1.1$. In the outer stream $\zeta\ge\gamma^2vs-\gamma(\kappa a+\frac{1-s^2}2)\theta-\frac{\kappa as}{2v}\theta^2$, which is smallest for $s=0.8$ and then larger than $0.09$. In the inner stream $w^2\le\max(0.2292,\,-0.0044+0.19/\varrho)$, the fall to $\varrho=0.39$ takes a time $>1.14$, and $\zeta\ge0.7\,\gamma^2vs$. \emph{Lemma~\ref{lem:thinmotions}\ref{thin:coll}:} $\beta=0.6036$, $\mu=\frac{0.902}{0.9}$, $zN^2<1.48$ for $z\le\frac1{1.4}$, and $W_-(\frac12)<1.1$. The rest mass is $\mu$ in the limit.
\end{proof}

\begin{proposition}[the radius is a free function]\label{prop:free}
Let the data be as in Theorem~\textup{\ref{thm:B}}, with small $\ell$, and let $T_0>0$. There is $\delta_0>0$ such that for every $\mathsf r\in C^\infty([0,\infty))$ with $\mathsf r=0$ near $0$, $\mathsf r'=0$ on $[T_0,\infty)$ and $|\mathsf r|+|\mathsf r'|+|\mathsf r''|\le\delta_0$ the data have a development with the properties in Theorem~\textup{\ref{thm:A}\ref{A:eq}} in which the inner surface of the body has the radius $r_0+\mathsf r(\tau)$ at the proper time $\tau$ after the sweep. It is future causally geodesically complete. Different functions $\mathsf r$ give spacetimes that are not isometric.
\end{proposition}
\begin{proof}
Near the state of rest $\partial\alpha/\partial\vartheta\ge2c>0$ (proof of Proposition~\ref{prop:motions}). So the equation $\alpha=\mathsf r''$ can be solved for $\vartheta$ as a smooth function of $R$, $U^2$, $y$ and $\mathsf r''$, with the value $\vartheta_A(\ell)$ in the state of rest for $\mathsf r''=0$. We insert $R=r_0+\mathsf r$, $U=\mathsf r'$ and determine $y$ from $y'=\mathsf r'\chi y/R$. For small $\delta_0$ the state stays close to the state of rest for $\tau\le T_0$, and after that nothing changes. So \eqref{eq:strict} holds. Sections~\ref{sec:avspaces} and~\ref{sec:exact} apply without change. For $\tau\ge T_0$ the average is static, so the proof of Proposition~\ref{prop:complete} for $\Ac$ gives completeness. By the proof of Proposition~\ref{prop:iso} the function $\mathfrak e(t_F)$ is invariant under isometries. As $dt_F=(1+\mathsf r'^2)^{1/2}d\tau$, it determines $\mathsf r$.
\end{proof}

\subsection{Other matter}\label{sec:other}
In all spacetimes constructed here the density is bounded, for given data uniformly in $T$. The scaling at the beginning of Section~\ref{sec:setting} therefore shows that Theorems~\ref{thm:A} and~\ref{thm:B} hold for every barotropic law whose pressure vanishes below some density $\rho_1>0$, whatever it is above, for all masses $M$ above a bound that depends only on $\rho_1$ and on the data in units of $M$. An example is the two-phase model of Christodoulou \cite{Christodoulou1995}, in which matter is dust up to a fixed density and has the speed of sound $1$ above it.

\emph{Further results, not proved here.} The following statements are contained in manuscripts of the author that are unpublished and have not been refereed by human experts. The first three also rest on \cite{Paper1}. In the second and the third, as here, the dust is not in free fall after the contact, part of it is very fast, and the spherical symmetry is lost. Nothing in the present paper depends on these results.
\begin{itemize}
\item \emph{Gases with pressure at every density.} Let the energy density of a gas with the particle density $n$ be $n\big(1+n^{\Gamma-1}f(n^{\Gamma-1})\big)$ for small $n>0$, with $\Gamma>1$ and a smooth function $f$, $f(0)>0$; nothing is assumed for larger $n$. Examples are the ideal gas at constant entropy and the Fermi gas at temperature zero. For every $r_0\ge\frac{50}9M$ and all sufficiently large $M$ there are smooth data with the futures $\Ac$ and $\Bc_T$, $T\ge0$, for exactly this gas, with conserved particle number. The future $\Cc_T$ is obtained only for $\Gamma\ge2$. The gas is cold and dilute, and how large $M$ has to be is not estimated.
\item \emph{A thicker body.} For dust there are smooth data with the three futures in which the body at rest lies between $4M$ and $6M$. This is one explicit example, and the two streams are tuned to each other, as here. The classical solution was shown to exist for $\frac25M$ of proper time before the contact. This proof uses interval arithmetic.
\item \emph{Open sets within a class of data.} Let $0<a_1<1$. For dust in two thin shells that both fall inwards there are data such that the same data have a future in which all matter escapes to infinity and, for every $m$ from $a_1M$ to $M$, a future with a black hole of mass $m$. This holds for all data of a set that is open within the following class: $C^\infty$, spherically symmetric, asymptotically flat data with dust in two given shells and vacuum elsewhere, where density and second fundamental form are close in $C^1$ and the velocity in $C^2$. Nothing is claimed for a larger class. The shells are extremely relativistic; the proof needs Lorentz factors above $10^{21}$. For $m<M$ the exchange of momentum at the contact is chosen for the purpose. A body at rest is not among these futures.
\item \emph{Before the contact.} All futures in this paper contain the classical solution outside $J^+(\Kc)$, because we construct them so. More is true. Consider all globally hyperbolic developments of our data with a $C^{1,1}$ metric, one measurable density $\rho\ge0$ and velocity $u$, the first equation of \eqref{eq:dust} almost everywhere, and no loss of rest mass, that is $\nabla_a(\rho u^a)\ge0$, also not at $\Sigma$. Every development that is maximal in this class contains the classical solution outside $J^+(\Kc)$, up to an isometry that is the identity on the data. So in one and the same class the future is unique up to the contact, but not after it.
\end{itemize}

\subsection{Open questions}
Do the data of Theorem~\ref{thm:B} also allow black holes of other masses? Is there an open set of data with all three futures, and are there examples without any symmetry? Which futures are limits of solutions with a small viscosity, or of systems of many particles? And is there a natural condition that selects one of them? Conservation laws do not, and for dust the second law gives nothing beyond the conservation of rest mass.

\section{Verification and use of AI}\label{sec:ai}

The results and proofs in this paper were developed with an AI system (Claude, by Anthropic) that was directed by the author. The author chose the questions and organised the work and the checks; the mathematical arguments, the computations and the drafts of the text were produced by the AI system.
\responsibility{The author takes responsibility for the content. At the date of this text no human expert has checked the proofs.}

\emph{Who has read what.} An earlier and longer text with the same construction was read by three sessions of the AI system that had not written it. The first version of the present text was read by a further such session, which derived the formulas and estimates of Sections~\ref{sec:setting} to~\ref{sec:discussion} again. It found one step that was wrong as written, in the second part of the proof of Proposition~\ref{prop:iso}, steps that were missing in the proofs of Propositions~\ref{prop:gh} and~\ref{prop:complete}, and sentences that said more than is proved; the theorems needed only the words ``on average'' and ``smooth''. After the repair another such session read the whole text, derived the repaired passages again and found them correct up to small points. It compared the abstract and the introduction with the theorems, and Theorem~\ref{thm:flex} and the further results in Section~\ref{sec:other} with their sources. It did not derive all other proofs again, and it did not compare the sentences on the literature with the works cited. It then changed the argument for curves on the boundaries of the regions in the proof of Proposition~\ref{prop:gh}, one word in the proof of Proposition~\ref{prop:complete}, the last two sentences of the abstract, and sentences in Sections~\ref{sec:caveats}, \ref{sec:idea}, \ref{sec:earlier}, \ref{sec:rules} and~\ref{sec:other} and in the present section. One further session, which had made none of these changes, read them and found no error. The whole text has not been read again. All readers were sessions of the same AI system, so they are not independent like human referees, and their errors may be correlated.

\emph{What the theorems depend on.} Theorems~\ref{thm:A} and~\ref{thm:B} depend on Theorem~\ref{thm:flex}, which is taken from \cite{Paper1}, a preprint that has not been refereed by human experts. Its proof was not examined again for this paper. Propositions~\ref{prop:nofree} and~\ref{prop:nosym} and all of Sections~\ref{sec:body} to~\ref{sec:futures} do not depend on it.

\emph{Formal proof of a part.} Theorem~\ref{thm:flex} as it stands, with a density that is exactly equal to $n$, has not been checked in Lean in this generality. For dust, a version of it has been proved formally in Lean~4 with the library Mathlib (\texttt{theoremA\_bounded} and \texttt{boundary\_step} in \cite{Package}). In this version the density of the exact solution is not equal to $n$ but close to it, within any prescribed positive continuous function. The bounds at the boundary are included, and so is the extension by $g_0$ to a $C^{1,1}$ solution on an open subset of $\RR^4$. With this version all proofs in this paper remain valid; only the density in $\Omega$ is then $(1-X)E$ up to a factor that is as close to $1$ as we like. There is no formal proof that this version is sufficient here, and none for the averaged spacetimes and the statements on completeness and on black holes.

\emph{Role of the computer.} No step of the proofs in this paper needs a computer. The numerical inequalities in Lemmas~\ref{lem:sweepstrict}, \ref{lem:nocross}, \ref{lem:thinmotions} and Proposition~\ref{prop:bh} were in addition checked for all $0<\epsilon\le\frac1{10}$ in interval arithmetic with rational numbers, and those in Proposition~\ref{prop:bound} for the values given there. Lemma~\ref{lem:body} was checked by computing the Einstein tensor of \eqref{eq:g0} exactly at random rational values of all variables. The following was computed in ordinary floating point arithmetic: Figure~\ref{fig:futures}, the times of collapse and the length of the smooth past, the examples with finite thickness in Section~\ref{sec:caveats}, the free passage of the streams, and the sticking shell. These programs are not part of this text. At the last reading all were run again and gave these numbers.

\bibliographystyle{amsplain}
\bibliography{refs}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
\begin{thebibliography}{10}

\bibitem{AnYu2026}
Xinliang An and Sifan Yu, \emph{Formation of trapped surfaces for the
  {E}instein--{E}uler system}, 2026, Preprint, arXiv:2610.21124.

\bibitem{Andreasson2011}
H{\aa}kan Andr{\'e}asson, \emph{The {E}instein--{V}lasov system/kinetic
  theory}, Living Rev. Relativ. \textbf{14} (2011), no.~1, Paper No. 4.

\bibitem{BarkovBelinskiBisnovatyiKogan2002}
M.~V. Barkov, V.~A. Belinski, and G.~S. Bisnovatyi-Kogan, \emph{An exact
  general-relativity solution for the motion and intersections of
  self-gravitating shells in the field of a massive black hole}, J. Exp. Theor.
  Phys. \textbf{95} (2002), no.~3, 371--391.

\bibitem{Bick2025}
David Bick, \emph{Caustics in the spherically symmetric {E}instein-dust
  system}, 2025, Preprint, arXiv:2512.07812.

\bibitem{Bondi1947}
Hermann Bondi, \emph{Spherically symmetrical models in general relativity},
  Mon. Not. R. Astron. Soc. \textbf{107} (1947), 410--425.

\bibitem{Burnett1989}
Gregory~A. Burnett, \emph{The high-frequency limit in general relativity}, J.
  Math. Phys. \textbf{30} (1989), no.~1, 90--96.

\bibitem{CardosoRocha2016}
Vitor Cardoso and Jorge~V. Rocha, \emph{Collapsing shells, critical phenomena,
  and black hole formation}, Phys. Rev. D \textbf{93} (2016), no.~8, 084034.

\bibitem{ChiodaroliDeLellisKreml2015}
Elisabetta Chiodaroli, Camillo De~Lellis, and Ond{\v{r}}ej Kreml, \emph{Global
  ill-posedness of the isentropic system of gas dynamics}, Comm. Pure Appl.
  Math. \textbf{68} (2015), no.~7, 1157--1190.

\bibitem{ChiodaroliEtAl2021}
Elisabetta Chiodaroli, Ond{\v{r}}ej Kreml, V{\'a}clav M{\'a}cha, and Sebastian
  Schwarzacher, \emph{Non-uniqueness of admissible weak solutions to the
  compressible {E}uler equations with smooth initial data}, Trans. Amer. Math.
  Soc. \textbf{374} (2021), no.~4, 2269--2295.

\bibitem{ChoquetBruhatFriedrich2006}
Yvonne Choquet-Bruhat and Helmut Friedrich, \emph{Motion of isolated bodies},
  Classical Quantum Gravity \textbf{23} (2006), no.~20, 5941--5949.

\bibitem{ChoquetBruhatGeroch1969}
Yvonne Choquet-Bruhat and Robert Geroch, \emph{Global aspects of the {C}auchy
  problem in general relativity}, Comm. Math. Phys. \textbf{14} (1969), no.~4,
  329--335.

\bibitem{Christodoulou1995}
Demetrios Christodoulou, \emph{Self-gravitating relativistic fluids: a
  two-phase model}, Arch. Rational Mech. Anal. \textbf{130} (1995), no.~4,
  343--400.

\bibitem{ChruscielGrant2012}
Piotr~T. Chru{\'s}ciel and James D.~E. Grant, \emph{On {L}orentzian causality
  with continuous metrics}, Classical Quantum Gravity \textbf{29} (2012),
  no.~14, 145001.

\bibitem{ClarkeODonnell1992}
C.~J.~S. Clarke and N.~O'Donnell, \emph{Dynamical extension through a
  space-time singularity}, Rend. Sem. Mat. Univ. Politec. Torino \textbf{50}
  (1992), no.~1, 39--60.

\bibitem{DeLellisSzekelyhidi2009}
Camillo De~Lellis and L{\'a}szl{\'o} Sz{\'e}kelyhidi, Jr., \emph{The {E}uler
  equations as a differential inclusion}, Ann. of Math. (2) \textbf{170}
  (2009), no.~3, 1417--1436.

\bibitem{DeLellisSzekelyhidi2010}
\bysame, \emph{On admissibility criteria for weak solutions of the {E}uler
  equations}, Arch. Ration. Mech. Anal. \textbf{195} (2010), no.~1, 225--260.

\bibitem{Package}
Sebastian Drazsky, \emph{Formal proofs and numerical checks for two papers on
  perfect fluids in general relativity}, 2027, Version 1.0, Lean~4 and Python,
  \url{https://github.com/sebastiandrazsky/einstein-fluids}.

\bibitem{Paper1}
\bysame, \emph{A {N}ash--{K}uiper theorem for perfect fluids in general
  relativity}, 2027, Preprint,
  \url{https://github.com/sebastiandrazsky/einstein-fluids}.

\bibitem{Paper2}
\bysame, \emph{Smooth data, many futures: non-uniqueness after shock formation
  for the {E}instein--{E}uler equations}, 2027, Preprint,
  \url{https://github.com/sebastiandrazsky/einstein-fluids}.

\bibitem{Einstein1939}
Albert Einstein, \emph{On a stationary system with spherical symmetry
  consisting of many gravitating masses}, Ann. of Math. (2) \textbf{40} (1939),
  no.~4, 922--936.

\bibitem{FazziniMehmood2025}
Francesco Fazzini and Hassan Mehmood, \emph{Weak solutions in {E}instein theory
  and beyond}, Phys. Rev. D \textbf{112} (2025), 064064, arXiv:2505.01846.

\bibitem{FouresBruhat1958}
Yvonne Four{\`e}s-Bruhat, \emph{Th{\'e}or{\`e}mes d'existence en m{\'e}canique
  des fluides relativistes}, Bull. Soc. Math. France \textbf{86} (1958),
  155--175.

\bibitem{FrauendienerKlein1995}
J{\"o}rg Frauendiener and Christian Klein, \emph{On crossing dust shells}, J.
  Math. Phys. \textbf{36} (1995), no.~7, 3632--3643.

\bibitem{GreenWald2011}
Stephen~R. Green and Robert~M. Wald, \emph{New framework for analyzing the
  effects of small scale inhomogeneities in cosmology}, Phys. Rev. D
  \textbf{83} (2011), no.~8, 084020.

\bibitem{Hong2026}
C.~M. Hong, \emph{Three impossible values in {E}instein's 1939 binding-energy
  table and a threshold for gravitational collapse}, 2026, Preprint,
  hexagon:2612.10650, \url{https://hexagonmath.org/abs/2612.10650}.

\bibitem{HusainMehmood2025}
Viqar Husain and Hassan Mehmood, \emph{Shock waves in classical dust collapse},
  Phys. Rev. Research \textbf{7} (2025), 033215, arXiv:2504.14883.

\bibitem{IdaNakao1999}
Daisuke Ida and Ken-ichi Nakao, \emph{Collision of time-like shells in
  spherically symmetric spacetime}, Progr. Theoret. Phys. \textbf{101} (1999),
  no.~5, 989--1000.

\bibitem{Kuiper1955a}
Nicolaas~H. Kuiper, \emph{On {$C^1$}-isometric imbeddings. {I}}, Nederl. Akad.
  Wetensch. Proc. Ser. A \textbf{58} (1955), 545--556.

\bibitem{KunzingerEtAl2014}
Michael Kunzinger, Roland Steinbauer, Milena Stojkovi{\'c}, and James~A.
  Vickers, \emph{A regularisation approach to causality theory for
  {$C^{1,1}$}-{L}orentzian metrics}, Gen. Relativity Gravitation \textbf{46}
  (2014), no.~8, Paper No. 1738.

\bibitem{KunzingerSteinbauerVickers2015}
Michael Kunzinger, Roland Steinbauer, and James~A. Vickers, \emph{The {P}enrose
  singularity theorem in regularity {$C^{1,1}$}}, Classical Quantum Gravity
  \textbf{32} (2015), no.~15, 155010.

\bibitem{Minguzzi2015}
Ettore Minguzzi, \emph{Convex neighborhoods for {L}ipschitz connections and
  sprays}, Monatsh. Math. \textbf{177} (2015), no.~4, 569--625.

\bibitem{NakaoIdaSugiura1999}
Ken-ichi Nakao, Daisuke Ida, and Naoshi Sugiura, \emph{Crossing of spherical
  massive shells in vacuum space-time}, Progr. Theoret. Phys. \textbf{101}
  (1999), no.~1, 47--71.

\bibitem{Nash1954}
John Nash, \emph{{$C^1$} isometric imbeddings}, Ann. of Math. (2) \textbf{60}
  (1954), no.~3, 383--396.

\bibitem{Nolan2003}
Brien~C. Nolan, \emph{Dynamical extensions for shell-crossing singularities},
  Classical Quantum Gravity \textbf{20} (2003), no.~4, 575--585.

\bibitem{DAmbrosio2026}
{Nth Research Collective} and Ian D'Ambrosio, \emph{Prescribing black hole mass
  fractions in spherical {E}instein--{V}lasov collapse}, 2026, Preprint,
  hexagon:2612.10112, \url{https://hexagonmath.org/abs/2612.10112}.

\bibitem{NunezOliveiraSalim1993}
Dar{\'i}o N{\'u}{\~n}ez, H.~P. de~Oliveira, and Jos{\'e} Salim, \emph{Dynamics
  and collision of massive shells in curved backgrounds}, Classical Quantum
  Gravity \textbf{10} (1993), no.~6, 1117--1126.

\bibitem{OppenheimerSnyder1939}
J.~Robert Oppenheimer and Hartland Snyder, \emph{On continued gravitational
  contraction}, Phys. Rev. \textbf{56} (1939), 455--459.

\bibitem{PapapetrouHamoui1967}
A.~Papapetrou and A.~Hamoui, \emph{Surfaces caustiques
  d{\'e}g{\'e}n{\'e}r{\'e}es dans la solution de {T}olman. {L}a singularit{\'e}
  physique en relativit{\'e} g{\'e}n{\'e}rale}, Ann. Inst. H. Poincar{\'e}
  Sect. A \textbf{6} (1967), no.~4, 343--364.

\bibitem{Penrose1965}
Roger Penrose, \emph{Gravitational collapse and space-time singularities},
  Phys. Rev. Lett. \textbf{14} (1965), no.~3, 57--59.

\bibitem{Smith2026}
Matt Smith, \emph{Shell crossing and the dynamical formation of thin shells in
  the collapse of self-gravitating relativistic dust}, 2026, Preprint,
  arXiv:2611.22970.

\bibitem{Tolman1934}
Richard~C. Tolman, \emph{Effect of inhomogeneity on cosmological models}, Proc.
  Natl. Acad. Sci. USA \textbf{20} (1934), 169--176.

\bibitem{YodzisSeifertMuller1973}
Peter Yodzis, Hans-J{\"u}rgen Seifert, and Henning M{\"u}ller~zum Hagen,
  \emph{On the occurrence of naked singularities in general relativity}, Comm.
  Math. Phys. \textbf{34} (1973), 135--148.

\end{thebibliography}

\end{document}